\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[letterpaper,textwidth=5.82in,textheight=8.83in,centering]{geometry}
\usepackage{microtype,needspace}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdfauthor={Rui Lv},pdftitle={Hereditarily Countable Sets Common to Models of Determinacy}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\GCH}{\mathsf{GCH}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\R}{\mathbb R}
\newcommand{\Pow}{\mathcal P}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\bS}{\boldsymbol{\Sigma}}
\newcommand{\bP}{\boldsymbol{\Pi}}
\newcommand{\bD}{\boldsymbol{\Delta}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\WO}{\mathrm{WO}}
\newcommand{\Nm}{\mathsf{N}}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Ord}{Ord}
\DeclareMathOperator{\dom}{dom}
\begin{document}
\title[Common sets in models of determinacy]
{Hereditarily Countable Sets Common to Models of Determinacy}
\author{Rui Lv}
\address{College of Science, Xihua University}
\email{lvr@xhu.edu.cn}
\begin{abstract}
We work in $\ZFC+\Det(\bS^1_2)$. For certain families of
transitive class models of $\ZF+\DC+\Det(\bS^1_3)$, we prove that
the sets hereditarily countable in every member are precisely the
common sets of rank below the least $\omega_1$ among the models.
We construct a single hierarchy and identify each such
intersection with the level indexed by this minimum. In
particular, enlarging a family within this class changes the
intersection exactly when the minimum decreases. We also prove
that every such intersection satisfies ${\ZFC+\GCH+(V=\HOD)}$ and
has unboundedly many fully elementary rank segments.
\end{abstract}

\maketitle
\section{The intersection problem}\label{sec:intro}

Let $\A$ be a family of transitive class models of set theory
containing all ordinals. The intersection
$\bigcap_{X\in\A}\HC^X$, taken in the ambient universe $V$,
consists of the sets hereditarily countable in each $X$.
Must every such set have a single real that presents it in
every model? The set of all common
reals provides a counterexample. For the families studied here we show
that
\[
                        H=\bigcap_{X\in\A}\Pow(\omega)^X
\]
belongs to each $X$ as a countable set. Yet no real in all the
models codes an enumeration $(x_n:n<\omega)$ of $H$. Otherwise
$\{n:n\notin x_n\}$ would be a common real missing from the
enumeration. A common presentation of $H$ by a rooted membership relation
on integers would yield such an enumeration. List the nodes
immediately below the root in increasing numerical order.
For each node on this list, the models agree on its collapse
value. They therefore obtain the same enumeration of $H$. Thus the set $H$ belongs to the intersection
even though no presentation of it does.

\subsection{The hierarchy and the families}
Work in $\ZFC+\Det(\bS^1_2)$. By a \emph{universe} we mean a transitive
class model of $\ZF+\DC+\Det(\bS^1_3)$ that contains all ordinals
and is definable in $V$ from a set parameter.
Section~\ref{sec:diagrams} specifies how we treat families of
such classes. Boldface allows real parameters.
Write $\theta_X=\omega_1^X$ and $\Omega_1=\omega_1^V$.

Fix a computably enumerable theory $T\supseteq\ZF+\DC$ in the
language of membership. A diagram is a real giving truth tables
for finite tuples of distinguished ordinals and witnesses supported
by such tuples. The tables can be read on arbitrary well-orders.
By the decoding theorem of the companion paper
\cite[Definition~3.1 and Theorem~3.2]{Spectra}, each diagram $b$
that passes the coherence and well-foundedness test $G_T$
determines a transitive class model $Y_b$ of $T$.
We recall the test and the decoding in
Section~\ref{sec:diagrams}. We assume that every $Y_b$ is
a universe and that each real belongs to some $Y_b$. Our families may also
include other universes, which need neither arise from diagrams
nor satisfy $T$. The \emph{height} of a passing diagram $b$ is
$\theta_b=\omega_1^{Y_b}$.

Call a set of reals $\Pi^1_3(z)$-bounded if existential quantification
over it preserves $\Pi^1_3(z)$ \cite[Section~3B]{Ksets}.
Write $Q(z)$ for the classical $Q_3(z)$, the largest such set
\cite[Theorem~2.3 and Section~4]{KMS}.
By Theorem~\ref{thm:reals}, $Q(z)$ consists of the reals common
to all $Y_b$ containing $z$.

A presentation $z$ of a hereditarily countable set $S$ is a rooted
well-founded extensional code for its transitive closure including
$S$. For $A\subseteq S$, the real $a_z(A)$ marks the nodes immediately
below the root whose collapse values belong to $A$. Put
\[
       \D(S)=\{A\subseteq S:a_z(A)\in Q(z)
                           \text{ for every presentation }z\text{ of }S\}.
\]
Starting at $W_0=\varnothing$, set $W_{\xi+1}=\D(W_\xi)$ and
take unions at limits. The recursion reaches $\Omega_1$ and uses
neither the family nor $T$.

\begin{mainthm}[Intersection]\label{thm:intersection}
Let $\A$ be a family of universes containing all interpretations
of at least one of the following families of diagrams:
\begin{enumerate}
\item the tail $F_{\geq\delta}=\{b:G_T(b),\ \theta_b\geq\delta\}$
for some $\delta<\Omega_1$;
\item the nonempty family $F_{=\delta}=\{b:G_T(b),\ \theta_b=\delta\}$
for some $\delta<\Omega_1$;
\item a nonempty lightface $\Sigma^1_3$ family of passing diagrams,
possibly for another effective theory as in
Section~\ref{sec:presentations}.
\end{enumerate}
For $\theta=\min_{X\in\A}\theta_X$ we have
\[
             \bigcap_{X\in\A}\HC^X
                 =\bigcap_{X\in\A}V_\theta^X=W_\theta .
\]
\end{mainthm}

If a passing diagram has height $\delta$, the intersections over
$F_{\geq\delta}$ and $F_{=\delta}$ both equal $W_\delta$.
Adding a universe of smaller height cuts the intersection down
to the corresponding rank segment, even if that universe has no
diagram.

By Theorem~\ref{thm:subsets} with $S=\omega$ and
Proposition~\ref{prop:operation}, $H=\D(\omega)$ even after
adding other universes. Taking all passing diagrams in
Theorem~\ref{thm:reals} gives $\D(\omega)=Q_3$.

\begin{mainthm}[Realized heights]\label{thm:structure}
Suppose $\theta<\Omega_1$ is realized, that is,
$\theta=\omega_1^{X_*}$ for some universe $X_*$. Then
\[
 W_\theta\models\ZFC+\GCH+(V=\HOD).
\]
There are unboundedly many fully elementary rank segments:
\[
 \forall\eta<\theta\ \exists\xi\in(\eta,\theta)\
                              (W_\xi\prec W_\theta).
\]
Moreover $W_\theta\in\HOD^X$ for every universe $X$ with
$\theta_X\geq\theta$.
\end{mainthm}

The last assertion concerns the whole set $W_\theta$ in $X$.
To show that every element is ordinal definable within $W_\theta$
itself, we first well-order the level using a predicate defined
in $V$. Proposition~\ref{prop:internal} defines this predicate
inside $W_\theta$. Corollary~\ref{cor:coherent} gives a common
well-ordering rule for all levels satisfying $\ZF$. For any two
such levels, the order on the smaller is an initial segment of
the order on the larger.

Theorem~\ref{thm:structure} leaves open whether the reflecting
ordinals $\xi$ are realized. To obtain a club of realized heights
whose levels are elementary in $W_{\Omega_1}$, we use an
additional hypothesis. Let $M(\delta)$ be the intersection of
$\HC^{Y_b}$ over $b\in F_{\geq\delta}$.

\begin{mainthm}[Realization and elementarity]\label{thm:club}
Suppose in addition that a measurable cardinal $\kappa$ in $V$
is the ordinal height of a transitive set $B\models T$ containing
all reals of $V$. There is a club $C\subseteq\Omega_1$ such that
each $\delta\in C$ equals $\theta_b$ for some passing $b$ with
$Y_b\equiv B$ in the pure language of membership. For
$\delta<\epsilon$ in $C$,
\[
       M(\delta)=W_\delta\in W_\epsilon=M(\epsilon),\qquad
                 W_\delta\prec W_\epsilon\prec W_{\Omega_1}.
\]
Also $W_{\Omega_1}\models\ZFC+\GCH+(V=\HOD)$.
\end{mainthm}

\subsection{From common reals to common sets}
Kechris gives two characterizations of $Q_3$ due to Martin
and Solovay. It is the largest $\Pi^1_3$-bounded set
\cite[Theorem~(3B-3)]{Ksets}, and $x\in Q_3$ exactly when some
countable ordinal $\gamma$ satisfies $x\in\Delta^1_3(u)$ for
every code $u$ of $\gamma$ \cite[Theorem~2.1]{Kord}.
Both characterizations hold under $\Det(\bD^1_2)$
\cite[Theorem~2.40(1),(6)]{Steel16}.
Proposition~\ref{prop:erase} adapts Kechris's argument to remove
a height parameter from $Q(z\oplus u)$.

Kechris, Martin and Solovay \cite[Theorems~7.1 and~9.1(vi)]{KMS}
obtain $Q_3$ by intersecting the reals of all $\Sigma^1_2$-correct
$\omega$-models of a suitable recursive theory of analysis, or of
all $\Sigma^1_2$-correct standard models of a suitable recursive
set theory, when such models exist. Under their determinacy
hypotheses, Chan, M\"uller, Schlutzenberg and Siskind
\cite[Theorem~4.2]{CMSS} obtain $Q_3$ by intersecting the
$\Sigma^1_3$-elementary substructures of the reals.

Restricting an intersection to a prescribed family can enlarge it.
Suppose the diagrams form a nonempty lightface $\Sigma^1_3$ set.
Each diagram gives an arithmetic list of the reals in its
interpretation. A common real is therefore arithmetical in
each diagram and belongs to $Q_3$ by the hull theorem
\cite[Theorem~3.3 and Section~4]{KMS}.
For subsets of $S$ we need lists in the coordinates of an
arbitrary external presentation $z$ of $S$, even when no model
in the family contains $z$. Theorem~\ref{thm:subsets} shows
that a subset is common precisely when it passes the $Q(z)$
test for every such $z$.

Woodin's $Q_3(S)$ also concerns common subsets
\cite[Definition~4.66]{Woodin}. For $S\in\HC^V$ he considers
inner models of $\ZFC$ containing $S$ in which some
$\delta$ with $\rank(S)<\delta<\Omega_1$ is Woodin. When such
models exist, $Q_3(S)$ consists of the subsets of the transitive
closure of $S$ belonging to all of them. Our $\D(S)$ acts on
subsets of $S$ itself and computes the intersection for the
diagram families of Theorem~\ref{thm:intersection}.

Under projective determinacy, Becker and Kechris
\cite[Theorems~1 and~2]{BK} show that $L[T_3]$ is independent of
the choice of complete set and regular scale and contains certain
sets of ordinals defined from a norm.
Under the axiom of determinacy, Becker \cite[Theorem~4.9]{Becker}
computes in $H_{2n+1}$ the order type of a well-order of
$\Pow(\lambda)$ for $\Pi^1_{2n+1}$-reliable
$\lambda<\boldsymbol{\delta}^1_{2n+1}$
(see also \cite[Theorem~2.23]{Steel16}).
Assuming determinacy in $L(\R)$, Steel
\cite[Theorem~8.21 and Corollary~8.22]{Steel} identifies the
relevant $H_\Gamma$ as extender models and proves GCH in
$\HOD^{L(\R)}$.

The model $L(Q_3)$ has exactly $Q_3$ as its reals and satisfies
choice and GCH \cite[Theorem~12.2(i),(iv)]{KMS}.
For a realized $\theta=\omega_1^{X_*}$, $W_\theta$ has the same
reals by Theorem~\ref{thm:intersection} applied to the tail at
$\theta$ together with $X_*$. Agreement on reals leaves open
which subsets of larger ordinals occur in $W_\theta$.
For Theorem~\ref{thm:structure} we construct, inside $W_\theta$,
an injection from $\Pow(\alpha)$ into $\alpha^+$ for each infinite
cardinal $\alpha$ of that model.

\subsection{Outline of the proof}
The companion paper \cite{Spectra} studies $\Sigma_2$ theories and
uniformly definable reals. Here the models may share a set without
sharing a presentation of it. Let $A$ be a $\Pi^1_3(z)$ set of reals
with $z\in X$. Section~\ref{sec:reals} shows that $A\cap X$ is an
initial segment of a prewellordering of the set defined by the
same formula in $X$. If $A$ is bounded at $z$, we show that
$A\cap X$ lies inside $Q(z)^X$. An enumeration of this segment in
$X$ then lets us rule out any point of $A$ outside $X$.

In Theorem~\ref{thm:subsets} we match an arbitrary external
presentation of $S$ to each diagram. The resulting lists use
the same coordinates. For tails and nonempty fixed-height families we index
the lists using any code of $\delta$, so we can eliminate that
parameter. Section~\ref{sec:hierarchy} iterates $\D$ and treats
families defined by a lightface $\Sigma^1_3$ formula with codes
for finitely many countable ordinals as inputs. Varying the codes
independently must leave the same nonempty family.

Suppose $\theta=\omega_1^{X_*}<\Omega_1$.
For $\alpha<\theta$ and $A\in W_\theta$ with $A\subseteq\alpha$,
Section~\ref{sec:names} gives $A$ a name, a finite tuple of ordinals
below $\theta$. For infinite $\alpha$ the construction uses
category in $X_*$. Ordering the names yields choice in
$W_\theta$. For each infinite cardinal $\alpha$ of $W_\theta$,
the collapse in Section~\ref{sec:successor} gives every subset
of $\alpha$ in $W_\theta$ a name whose second ordinal is below
$(\alpha^+)^{W_\theta}$.
Counting these names in $W_\theta$ gives GCH.

A second collapse lets us test names inside $W_\theta$.
For each invariant lightface $\Pi^1_3$ test on presentations,
Proposition~\ref{prop:internal} gives two parameter-free $\Sigma_2$
formulas defining the test and its complement on $W_\theta$,
even for sets with no presentation in $W_\theta$.
Section~\ref{sec:heights} studies which heights occur and proves
Theorem~\ref{thm:club}.

\section{Universes, diagrams, and codes}\label{sec:diagrams}

\subsection{Conventions}
In $V$ we assume $\ZFC+\Det(\bS^1_2)$. We write $\R=2^\omega$,
identify a real with a subset of $\omega$, and code sequences of
integers by their graphs. The real $z\oplus u$
interleaves the bits of $z$ and $u$. Lightface pointclasses allow only the indicated real parameters;
boldface pointclasses allow arbitrary real parameters in the universe
in question. Determinacy concerns games of length $\omega$ on the
integers. We can interchange the players by inserting an initial
dummy move. In particular our determinacy hypotheses cover the
dual payoffs.

A \emph{universe} $X$ in this paper is a transitive class containing
all ordinals, defined by a fixed formula of set theory with a set
parameter. We require
\[
                 X\models\ZF+\DC+\Det(\bS^1_3).
\]
Determinacy here refers to games in $X$. Write $\R^X=\Pow(\omega)^X$,
$\theta_X=\omega_1^X$ and $\Omega_1=\omega_1^V$; thus
$\theta_X\leq\Omega_1$. A parameter used to define $X$ in $V$ is not thereby
a parameter for definitions over $X$. We interpret each standard formula in $X$ by
relativizing its quantifiers to the formula defining $X$.

For a nonempty, uniformly defined family indexed by a set,
separation on any one of the sets being intersected gives the
intersection in $V$. We also allow additional universes one
definition at a time. In this reading,
we specify a member attaining the minimum height and require the
lower bound on the heights separately for every member. We first
prove equality for the uniformly given part up to its own minimum,
then check membership in each additional universe. A single
quantification over all definitions instead requires a metatheory
with satisfaction for $V$ and separation for that predicate.

\subsection{Diagrams}
A diagram passing the test below is a \emph{good code} in the
terminology of \cite[Definition~3.1]{Spectra}. Its tables on finite orders
serve two purposes. They give a countable copy of a downward
closed part of a class and answer questions about the
\emph{whole} class. Fix a computably enumerable
theory $T$ extending $\ZF+\DC$ in the language of membership, with
its enumeration. At length $n<\omega$ the addresses are
\[
            c_i\quad(i<n),\qquad u_{s,m}\quad(s\subseteq n,\ m<\omega).
\]
Their supports are $\{i\}$ and $s$, respectively. A real $b$ gives a
table $b_n$ of answers to formulas with assignments of these addresses,
for every $n$. An increasing injection between finite orders acts on
the supports and fixes the integer labels.

\begin{definition}\label{def:diagram}
A diagram passes the test $G_T$ if it satisfies the following conditions.
\begin{enumerate}
\item Equality is an equivalence relation respected by membership.
The tables obey substitution and the compositional truth clauses.
An existential answer is positive exactly when some address in
the same table witnesses it. All axioms of $T$ hold. Increasing
injections preserve all answers.
\item The $c_i$ are strictly increasing ordinals. If $i$ follows
the support of $v$, then $\rank(v)<c_i$. Whenever this last inequality
holds, replacing the indices of $v$ that lie strictly after $i$
by any increasing tuple of the same length above $i$ leaves $v$
unchanged modulo table equality. The comparison is made in a common table, also for overlapping
tuples.
\item On each well-order on a subset of $\omega$ there is no infinite
descending membership sequence of finitely supported addresses.
To read a relation, move the union of the supports in order to a
finite ordinal and consult its table.
\end{enumerate}
\end{definition}

In the second clause, a support entirely before $i$ guarantees
the rank inequality. The tail rule requires only the rank inequality,
even for a support extending beyond $i$.

We use the decoding theorem of the companion paper
\cite[Theorem~3.2]{Spectra} together with the low-rank calculation
in its proof.
We spell out what is needed so that the intersection theorem can
also be read with these facts about diagrams as hypotheses.
The test is lightface $\Pi^1_2$. On success the finite-support rule
on the ordinals gives, by collapse, a uniformly definable transitive
class $Y_b$ containing all ordinals and satisfying $T$. Every member of $Y_b$
has an address of finite support and every standard formula has its table answer;
in particular the zero table gives the parameter-free theory. For
a common $b$, both the test and the decoded class are absolute
between transitive models of $\ZF+\DC$ with the same ordinals.

Our standing hypothesis on $T$ is that every $Y_b$ so obtained is a
universe in the above sense and
\begin{equation}\label{eq:supply}
        \forall z\in\R\ \exists b\in\R\
                     (G_T(b)\ \land\ z\in Y_b).
\end{equation}
The diagram may depend on $z$. Other universes need not satisfy $T$.

\subsection{The countable part of a diagram}
For a passing diagram put $\theta_b=\theta_{Y_b}$. Use supports in
$\omega$ and keep the addresses of rank below $c_0$, taking the
least integer representative for each equality class in a fixed
recursive numbering. Denote the resulting structure by $L_b$.
Its domain, membership $E_b$, and the table answers for each fixed
formula are arithmetic in $b$. By the low-rank collapse in the
decoding theorem, $L_b$ presents $V_{c_0}^{Y_b}$, where $c_0$ now
denotes its collapsed value. Indeed the tail rule fixes the value of each such address
when we keep position zero fixed and move its finitely many later
indices into $\omega$. The tables still answer questions about the whole interpretation,
even when all the addresses lie in this rank segment.

The first uncountable ordinal of $Y_b$ has an empty-support address:
apply the existential clause in the zero table to its defining
formula. Thus $\theta_b<c_0$, and the predecessors of the least
such address give an arithmetic-in-$b$ copy of $\theta_b$.
In particular $\theta_b<\Omega_1$. The same computation in any
universe containing $b$ makes $\theta_b$ countable there.
All members of $\HC^{Y_b}$ have rank below $\theta_b$, so all
occur in $L_b$. Their internal status is read by a fixed table
formula. In particular we obtain arithmetic lists of $\R^{Y_b}$:
use the tables to find addresses for subsets of $\omega$
and to test whether each numeral belongs to the indicated subset. The defining formula for the
$n$th finite ordinal is obtained effectively from $n$, so the bit
test is uniform in $n$.

Write $\WO_\gamma$ for all codes of well-orders of type $\gamma$
on subsets of $\omega$, including the empty order for $\gamma=0$.
Let $\WO$ be their union and $|u|$ the type of $u\in\WO$. For
$\delta<\Omega_1$ put
\[
              F_{\geq\delta}=\{b:G_T(b),\ \theta_b\geq\delta\}.
\]
This family contains a diagram of height strictly above $\delta$,
by \eqref{eq:supply} applied to a code of $\delta$. For \emph{each}
$u\in\WO_\delta$, membership in $F_{\geq\delta}$ is
$\Sigma^1_3(u)$: conjoin the test with the existence of an order
embedding of $u$ into the predecessor order just described.
The code $u$ need not belong to $Y_b$.

\Needspace{6\baselineskip}
For the fixed-height family
\[
              F_{=\delta}=\{b:G_T(b),\ \theta_b=\delta\}
\]
require the embedding to be onto. Surjectivity onto the predecessor
order is arithmetic in the proposed map and the codes, so
$F_{=\delta}$ is again $\Sigma^1_3(u)$ for each $u\in\WO_\delta$.
In this case no such $u$ can belong to $Y_b$ for $b\in F_{=\delta}$:
it would make $\theta_b$ countable there. Unlike the tail, the
fixed-height family may be empty.

\subsection{Presentations of sets}
We use $\HC$ for the sets $S$ such that the transitive closure
of $\{S\}$ is at most countable. A presentation $z$ is a well-founded
extensional relation on a subset of $\omega$, with a distinguished
root from which every point is reachable by finitely many steps to
a member. It presents the collapse value of the root. Validity is
$\Pi^1_1$; apart from well-foundedness the checks are arithmetic.
We use ordinary set codes for ordered tuples, so one presentation
retains all coincidences among their transitive closures.

In $\ZF$, the sets so presented are exactly $\HC$, by the Mostowski
collapse theorem \cite[Theorem~III.5.14]{Kunen} applied to the
coded set relation and, conversely, by
numbering the transitive closure. In particular $\HC$ is a set.
Well-foundedness and collapse are absolute for a code in $X$: an
internal ordinal rank rules out external descent and an external
well-founded relation remains well-founded on internal subsets.
The ranks of points of a transitive set form an initial segment
of the ordinals, by the recursion for rank. Hence a hereditarily
countable set has countable rank, in whichever universe supplies
the presentation.

\section{Bounded quantifiers and common reals}\label{sec:reals}

Two difficulties arise when we interpret a $\Pi^1_3$ definition
in $X$. The internal definition may admit extra reals, while
$X$ itself may omit some of the reals in the external set. We first recover
the true restriction as a set in $X$. Under a boundedness hypothesis
we then show that this restriction omits nothing.

\subsection{True initial segments}
Write $D(z)=\Delta^1_3(z)\cap\R$ for the reals that are
$\Delta^1_3(z)$ as subsets of $\omega$. We use the following consequences of periodicity both
in $V$ and in $X$. In either case we have $\ZF+\DC$ and at least
$\Det(\bS^1_2)$. For the choice conventions see
\cite[Section~7F]{Mos}. In particular, the hypothesis
$\Det(\bD^1_2)$ of the results on $Q_3$ used below holds
in both universes.

By the norm theorems for $\Pi^1_1$ and $\Sigma^1_2$ and the first
periodicity theorem applied to $\Sigma^1_2$
\cite[Theorems~4B.2, 4B.3, 6B.1 and Corollary~6B.2]{Mos},
$\Pi^1_3$ is a Spector pointclass
\cite[Section~4C]{Mos}. Here $\Sigma^1_2$ is closed under
existential quantification over reals. For a fixed $\Pi^1_3$ formula
$H(z,x)$ use the norm construction in these proofs, treating $z$
as a variable. Restrict the comparisons to each section $H_z$
and number its equivalence classes consecutively from zero.
Write $\nu_z(x)$ for the resulting position. For $\triangleleft$
equal to $<$ or $\leq$, the relations
\begin{equation}\label{eq:star}
   x\mathrel{\triangleleft_z^*} y
   \quad\Longleftrightarrow\quad
   x\in H_z\ \land\
   (y\notin H_z\ \lor\ \nu_z(x)\mathrel{\triangleleft}\nu_z(y))
\end{equation}
have fixed $\Pi^1_3$ definitions \cite[Theorem~4B.1]{Mos}.
Indeed, the tree norm, minimization over witnesses and comparison
game of the cited proofs specify formulas from the given presentation
of $H$. Restricting a prewellordering and renumbering leaves
the comparisons on a section unchanged. We use the same comparison
formulas in both universes.

\Needspace{9\baselineskip}
\begin{lemma}[True restriction]\label{lem:trace}
Suppose $z\in X$. Then $H_z\cap X$ is an initial segment, including
whole equivalence classes, of the internal prewellordering of $H_z^X$.
The two comparisons agree on that segment. The set $H_z\cap X$
belongs to $X$ and is definable there from $z$ and an ordinal.
This holds also for sections on the integers.
\end{lemma}

\begin{proof}
Shoenfield absoluteness \cite[Theorem~8F.10(i)]{Mos} applies to
common real parameters since $X$ is transitive, satisfies $\ZF$
and contains all the countable ordinals of $V$. A $\Sigma^1_3$
assertion true in $X$ is true in $V$ since its real witness
still satisfies the $\Pi^1_2$ matrix. By duality $H_z\cap X\subseteq H_z^X$.
Fix $y\in H_z\cap X$. In either universe,
$x\leq_z^* y$ is equivalent to $\neg(y<_z^* x)$. Indeed, if
$x$ lies outside the section in question, then $y<_z^* x$
by \eqref{eq:star}. Inside the section the equivalence follows
from totality. The negated comparison is $\Sigma^1_3$,
so if $X$ satisfies $x\leq_z^* y$, then so does $V$.
Conversely, a true comparison between common inputs holds
internally by its $\Pi^1_3$ definition.
Interchanging strict and weak comparisons gives the same conclusion
for $x<_z^* y$.
Let $\lambda$ be the order type of the quotient of the true
segment. This ordinal belongs to $X$. In $X$ we therefore obtain
the set $H_z\cap X$ by separating out the points of $H_z^X$
of internal position below $\lambda$.
\end{proof}

Applying the lemma on $\omega$ puts every real with a $\Pi^1_3(z)$
definition of its bits in $X$. In particular $D(z)\subseteq X$.
The lemma does not say that $X$ can identify the cut without
the ordinal parameter.

The parametrization and restricted quantification theorems
\cite[Theorems~4D.1(i), 4D.2 and 4D.3]{Mos} give a lightface
$\Pi^1_3$ graph $E(p,z,a)$, $p\in\omega$, single-valued in $a$,
whose outputs at $z$ exhaust $D(z)$, and the rule
\begin{equation}\label{eq:lowquant}
    R\in\Pi^1_3\quad\Longrightarrow\quad
    \{(z,y):\exists a\in D(z)\ R(a,z,y)\}\in\Pi^1_3.
\end{equation}
The bound does not use $y$. The effective universal relation and
the norm construction above give the same formula for $E$ in
both universes, with outputs restricted to binary sequences.
Consequently $a\in D(z)$ is expressed in both by the same
$\Pi^1_3$ formula $\exists p\in\omega\,E(p,z,a)$. In particular,
for $a,z\in X$, $a\in D(z)$ implies $a\in D(z)^X$.
We use transitivity of $\Delta^1_3$-reducibility
\cite[Section~1.2]{KMS} in the form $D(v)\subseteq D(z)$
whenever $v\in D(z)$, as well as closure under arithmetic
operations and finite joins.

\subsection{Nonmeagerness in two universes}
In Section~\ref{sec:names} we need to transfer a nonmeagerness
assertion from $X$ to $V$ even though its interpretation in $V$
can involve new reals.
A cylinder $[s]$ consists of all sequences extending a given finite
sequence $s$ in a nonempty countable discrete alphabet. Include
a numbering of the alphabet among the parameters when needed.

\begin{lemma}\label{lem:category}
In $\ZF+\DC+\Det(\bS^1_n)$, for $n=2,3$, a $\bS^1_{n+1}$
set of sequences has the Baire property. For $n=2$ the assertion
that a $\Sigma^1_3(z)$ set is nonmeager in a given cylinder is
$\Sigma^1_3$ uniformly in the parameters. If it holds in $X$ for
common parameters, it holds in $V$ for the external interpretation.
These assertions apply also to finite products.
\end{lemma}

\begin{proof}
Apply Kechris's theorem \cite[Exercise~6G.11(a)]{Mos} to
$\bP^1_n$, using determinacy for the dual payoff. This gives
the Baire property. By the game criterion in the hint, a
projection $\{g:\exists v\,R(g,v)\}$ is nonmeager in $[s]$
exactly when player I wins the Banach--Mazur game there in
which I also supplies $v$ one digit at a time and must achieve
$R(g,v)$. For a product of cylinders, remove the fixed prefixes
and use the product alphabet.

If $R$ is $\Pi^1_2(z)$, checking a strategy for I against every
play by II is $\Pi^1_2$ in the strategy and the parameters.
Existence of such a strategy is therefore uniformly $\Sigma^1_3$,
and a winning strategy in $X$ still wins in $V$ by Shoenfield
absoluteness.
\end{proof}

\subsection{Bounded sets}
Call $A\subseteq\R$ \emph{bounded at $z$} if
\begin{equation}\label{eq:bounded}
    R\in\Pi^1_3(z)\quad\Longrightarrow\quad
    \{y:\exists x\in A\ R(x,y)\}\in\Pi^1_3(z).
\end{equation}
We allow finite tuples of free variables and no other real
constants. We use the results of Kechris, Martin and Solovay
at $n=1$, with real parameter $z$ as in \cite[Section~4]{KMS}.
The change from Baire space to $2^\omega$ is harmless since
coding a sequence by its graph and decoding it are arithmetic.

By \cite[Theorem~2.3 and Remark~2.6]{KMS}, the sets bounded at
$z$ are exactly the $\Pi^1_3(z)$ subsets of $Q(z)=Q_3(z)$.
Both membership in $Q(z)$ and the projection in \eqref{eq:bounded}
with $A=Q(z)$ are uniformly $\Pi^1_3$ in all free variables,
including $z$ \cite[Propositions~4.1 and~4.2]{KMS}.
In particular, $D(z)\subseteq Q(z)$ by \eqref{eq:lowquant}.

\begin{lemma}\label{lem:bounded}
Every set $A$ bounded at $z$ is at most countable.
For $R\in\Pi^1_3(z)$ we have
\begin{equation}\label{eq:basis}
     \exists x\in A\ R(x,y)
      \quad\Longrightarrow\quad
     \exists x\in A\cap D(z\oplus y)\ R(x,y).
\end{equation}
\end{lemma}

The countability assertion follows from
\cite[Proposition~2.2(iii)]{KMS}.
For \eqref{eq:basis}, treat $y$ as a free variable before
specializing it. Then $A$ remains bounded at $z\oplus y$, so
$A\subseteq Q(z\oplus y)$. If $\{x\in A:R(x,y)\}$ is nonempty,
the basis theorem \cite[Theorem~5.4]{KMS} relativized to
$z\oplus y$ gives a member of this set in $D(z\oplus y)$.

\Needspace{6\baselineskip}
\begin{proposition}[Internal countability]\label{prop:count}
If $A$ is bounded at $z$ and $z\in X$, then $A\subseteq X$,
$A\in X$, and $X$ regards $A$ as at most countable.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:trace} the set $J=A\cap X$ belongs to $X$.
We claim that
\[
                 J\subseteq Q(z)\cap X\subseteq Q(z)^X .
\]
The first inclusion follows from boundedness. For the second
we use the comparison in the proof of \cite[Theorem~7.1]{KMS}
with $z$ as a parameter. In both universes the proof of
\cite[Proposition~4.1]{KMS} gives the same $\Pi^1_3$ formula
for $x\in Q(z)$. Apply the ordinal quantifier of
Lemma~\ref{lem:ordinal} below to the fixed test
$\forall u\in\WO_\gamma\ x\in D(z\oplus u)$ for a code of $\gamma$.
The resulting formula is downward absolute on common inputs by
Lemma~\ref{lem:trace}.

By Lemma~\ref{lem:bounded} in $X$, $Q(z)^X$ is countable there.
Take in $X$ a real $e$ listing $J$, allowing a subset of $\omega$
as domain. Its range in $V$ is still $J$. If the list misses
a point of $A$, apply \eqref{eq:basis} to the arithmetic test
for absence from the list. Some missing point then belongs to
$D(z\oplus e)\subseteq X$, contradicting the definition of $J$.
\end{proof}

\subsection{Intersections of lists}
The reals on a list may all belong to a universe even when
the parameter defining the list does not.

\begin{lemma}\label{lem:lists}
Let $I$ be a nonempty $\Sigma^1_3(z)$ set of reals. Suppose
$r_n(b,z)$, with arithmetic tests for valid indices and arithmetic
bit definitions, lists a set of reals for each $b\in I$.
The intersection $H$ of their ranges is a $\Pi^1_3(z)$ subset
of $Q(z)$ and hence is bounded at $z$. The formulas for membership
in $H$ and for projection over $H$ are uniform in $z$ whenever
the data are uniform and the index sets nonempty.
\end{lemma}

\begin{proof}
For $x\in H$ we have $x\in D(z\oplus b)$ for every $b\in I$,
since $x$ occurs on the arithmetic list for $b$. Thus $x$
belongs to the $\Sigma^1_3(z)$-hull of $I$, which is contained
in $Q(z)$ by \cite[Theorem~3.3 and Section~4]{KMS}.
The formula $\forall b\in I\ \exists n\ (x=r_n(b,z))$,
with $n$ restricted to valid indices, is $\Pi^1_3(z)$.
For projection over $H$, apply \cite[Proposition~4.2]{KMS}
to $x\in H\land R(x,y)$ with bound $Q(z)$.
\end{proof}

\Needspace{11\baselineskip}
\begin{theorem}[Common reals]\label{thm:reals}
For each $z$, the largest set $Q(z)$ bounded at $z$ satisfies
\begin{equation}\label{eq:Q}
          Q(z)=\bigcap_{G_T(b),\ z\in Y_b}\R^{Y_b}.
\end{equation}
The set $Q(z)$ belongs to every universe containing $z$ and is
countable there. For every nonempty lightface $\Sigma^1_3$
family of passing diagrams, the reals common to its
interpretations are exactly $Q(\varnothing)$.
\end{theorem}

\begin{proof}
By \eqref{eq:supply} the index set in \eqref{eq:Q} is nonempty.
It is $\Sigma^1_3(z)$ by the diagram test and the arithmetic
lists of Section~\ref{sec:diagrams}. For a fixed program for $T$,
Lemma~\ref{lem:lists} gives a uniform $\Pi^1_3$ definition of the
intersection and puts it inside $Q(z)$. Proposition~\ref{prop:count}
applied to $Q(z)$ gives the reverse inclusion and internal
countability. For a nonempty lightface $\Sigma^1_3$ subfamily,
apply the same two results with parameter $\varnothing$.
\end{proof}

\subsection{Removing codes for ordinals}
We use the following consequence of Kechris's ordinal basis
theorem \cite[Theorem~1.2]{Kord} in the form stated under
$\Det(\bD^1_2)$ in \cite[Section~1.2]{KMS}.

\begin{lemma}\label{lem:ordinal}
If $P(d,t)$ is $\Pi^1_3$ and its truth on well-orders depends only
on $|d|$ and $t$, then $\exists d\in\WO\ P(d,t)$ is $\Pi^1_3$ in $t$.
\end{lemma}

For infinite order types, invariance allows us to restrict to
codes with domain $\omega$. The finite types are covered by an
integer quantifier over the canonical finite orders.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:erase}
For $z\in\R$ and $\gamma<\Omega_1$,
\[
                  \bigcap_{u\in\WO_\gamma}Q(z\oplus u)=Q(z).
\]
\end{proposition}

\begin{proof}
We adapt the proof of \cite[Theorem~2.1]{Kord}, replacing
$D(z\oplus u)$ by $Q(z\oplus u)$. Put
$C_z=\bigcup_{\gamma<\Omega_1}\bigcap_{u\in\WO_\gamma}Q(z\oplus u)$.
For fixed $\gamma$ we quantify universally over codes isomorphic
to a given code of $\gamma$ and over isomorphisms witnessing this.
The resulting test is $\Pi^1_3$ and invariant under change of code. Thus
$x\in C_z$ is $\Pi^1_3$ in $z,x$ by Lemma~\ref{lem:ordinal}.
For $R\in\Pi^1_3(z)$ we have
\[
 \exists x\in C_z\ R(x,y)
 \ \Longleftrightarrow\
 \exists\gamma<\Omega_1\ \forall u\in\WO_\gamma\
 \exists x\in Q(z\oplus u)\ [x\in C_z\ \land\ R(x,y)] .
\]
From left to right the same $x$ works for every code of a
witnessing type. Conversely, choose any one code of the indicated
type. Its witness belongs to $C_z$ by the condition in brackets.
Apply \cite[Proposition~4.2]{KMS} to the innermost quantifier
and Lemma~\ref{lem:ordinal} to the invariant test on codes of
$\gamma$. Thus $C_z$ is bounded at $z$, so $C_z\subseteq Q(z)$.
Conversely $Q(z)$ remains bounded at $z\oplus u$ for every $u$
and hence lies in each of the displayed intersections.
\end{proof}

A single code can add reals. Given $x\notin Q(z)$, order
$\{2n+x(n):n\in\omega\}$ as usual and let $u$ code this order.
Then $|u|=\omega$ and $x\in D(z\oplus u)\subseteq Q(z\oplus u)$.

\section{Subsets independent of a presentation}\label{sec:presentations}

Fix $S\in\HC^V$. In a presentation $z$ of $S$ let $J_z$ be the
set of immediate predecessors of the root and write $s_i$ for the
collapse value of $i\in J_z$. Thus $i\mapsto s_i$ is a bijection
onto $S$. For each $A\subseteq S$ define its characteristic real,
with all bits off $J_z$ set to zero, by
\[
                    a_z(A)=\{i\in J_z:s_i\in A\}.
\]

\begin{definition}\label{def:D}
The following operation uses the largest bounded sets of
Theorem~\ref{thm:reals}:
\[
      \D(S)=\{A\subseteq S:\text{for every presentation }z
                       \text{ of }S,\ a_z(A)\in Q(z)\}.
\]
\end{definition}

The definition in terms of \eqref{eq:bounded} involves neither
diagrams nor a choice of $T$. For the complexity calculation,
however, we use \eqref{eq:Q} with one fixed program for $T$. To recover the actual family
$\D(S)$ in a universe where $S$ is hereditarily countable, we
will use one presentation available there. To identify the common
subsets of $S$, we must also consider presentations that the
universe may not contain.

\subsection{The actual operation inside a universe}
For a valid $z$ and $a\subseteq J_z$ let $K(z,a)$ mean that
\begin{equation}\label{eq:relabel}
       \forall z',j\quad
       (j:z\simeq z'\ \longrightarrow\ j[a]\in Q(z')).
\end{equation}
Isomorphisms preserve the roots. Take $K$ to be false on all other
inputs. In the antecedent only the arithmetic isomorphism test is
needed, since an isomorphic copy is valid. Thus $K$ is lightface
$\Pi^1_3$. Two presentations of $S$ are uniquely isomorphic by their
collapses, using reachability from the roots. Consequently
\[
           K_z=\{a:K(z,a)\}=\{a_z(A):A\in\D(S)\}.
\]
The identity in \eqref{eq:relabel} gives $K_z\subseteq Q(z)$.
It follows that $K_z$ is bounded at $z$: insert $K(z,a)$ into
the matrix of the restricted quantifier over $Q(z)$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:hc-trace}
Suppose a relation on finite tuples of hereditarily countable sets
has a lightface $\Pi^1_3$ test on presentations, invariant under
change of presentation. Its actual restriction to tuples from
$\HC^X$ belongs to $X$ and is ordinal definable there.
\end{lemma}

\begin{proof}
Include validity in the test. Lemma~\ref{lem:trace} gives the
true set of passing codes in $X$ as a set defined there using an
ordinal. Take the collapse values of the roots in $X$. Every
internal tuple has an internal presentation and the interpretation
is absolute, so this gives exactly the stated restriction.
\end{proof}

\begin{proposition}\label{prop:operation}
If $S\in\HC^X$, then $\D(S)\in\HC^X$. The graph of the actual
operation on $\HC^X$ is ordinal definable in $X$ and belongs to $X$.
Also $\D$ maps $\HC^V$ into $\HC^V$.
\end{proposition}

\begin{proof}
Choose in $X$ one presentation $z$ of $S$. By
Proposition~\ref{prop:count}, the true $K_z$ belongs to $X$ and
is at most countable there. In $X$ send each row $a$ to
$\{s_i:i\in a\}$. The range is $\D(S)$. Every element of its transitive closure
that is not already in the range belongs to the transitive closure
of $\{S\}$. The same
countability conclusion holds in $V$, since any given presentation
belongs to some $Y_b$ by \eqref{eq:supply}.

Given a presentation of $(S,A)$, check $A\subseteq S$ and let
$z$ be the restriction to the nodes reachable from $S$. To read
$a_z(A)$, test membership in the node for $A$ in the original
pair code. That node need not survive the restriction. These operations are arithmetic on the code.
Applying $K$ gives an invariant $\Pi^1_3$ test of $A\in\D(S)$.
Lemma~\ref{lem:hc-trace} therefore supplies its true restriction
to $(\HC^X)^2$. By the first part no member of any section is
missing. Taking sections of this one relation in $X$ gives the
claimed graph with a single ordinal parameter for all $S$.
\end{proof}

\subsection{The common subsets}
Let $F$ be a tail $F_{\geq\delta}$, a nonempty fixed-height family
$F_{=\delta}$, or a nonempty lightface $\Sigma^1_3$ family of
passing diagrams. In the last case we allow
a different computably enumerable theory, provided the same
decoding result holds and each interpretation in $F$ is a universe.
We take all the diagrams in $F$ for a single such theory.
The supply hypothesis \eqref{eq:supply} continues to refer to the
original $T$.

\begin{theorem}\label{thm:subsets}
If $S\in\HC^{Y_b}$ for every $b\in F$, then
\begin{equation}\label{eq:common}
             \D(S)=\{A\subseteq S:\forall b\in F\ (A\in Y_b)\}.
\end{equation}
\end{theorem}

\begin{proof}
The forward inclusion follows from Proposition~\ref{prop:operation}
and transitivity. For the converse fix a single $A$ on the right
and an arbitrary external presentation $z$ of $S$. No particular
$Y_b$ need contain $z$.

\smallskip\noindent\emph{Matching the coordinates.}
A match for $z$ in $L_b$ is an injection $q$ of the domain of $z$
into $L_b$ preserving and reflecting membership, with image closed
under $E_b$-predecessors. Require also a positive table answer to
the $\HC$ test at the image of the root. In particular the closure
condition just says that for every node $j$ and every valid address
$v$,
\[
               v\,E_b\,q(j)\ \Longrightarrow\
                       \exists i\ (q(i)=v).
\]
Here $i$ ranges only over the domain of $z$, and $v$ ranges
over integer representatives, not over arbitrary sets in $Y_b$. All the conditions on a proposed
real $q$ are arithmetic in $z,b,q$. Matches exist in $V$ for every
$b\in F$, because $S$ and its entire transitive closure occur in
the low structure. Conversely, collapse uniqueness makes the value
at $q(i)$ exactly $s_i$ for each $i\in J_z$.

\smallskip\noindent\emph{The lists.}
For each pair $(b,q)$ with $b\in F$ and $q$ a match, list, over all
addresses $v$ of $L_b$, the reals
\[
                        \{i\in J_z:q(i)\,E_b\,v\}.
\]
If $v$ represents $x$, its row is $a_z(S\cap x)$.
The set $S\cap x$ belongs to $Y_b$, but its row need not, since
the coordinates come from $z$.
Conversely every subset
of $S$ in $Y_b$ is hereditarily countable there, and hence has an
address in $L_b$. Thus the row $a_z(A)$ occurs on the list for every
$(b,q)$. Its position on the list may vary, but its bits are
fixed by the presentation. This argument includes $J_z=\varnothing$.

For the lightface family the pair indices form a nonempty
$\Sigma^1_3(z)$ set. Lemma~\ref{lem:lists} and maximality give
$a_z(A)\in Q(z)$. For a tail or a nonempty fixed-height
family, fix any $u\in\WO_\delta$. Use the embedding test of
Section~\ref{sec:diagrams}, requiring surjectivity in the
fixed-height case. For each $b\in F$ both the embedding and a
match for $z$ exist in $V$. Thus the pair indices form a nonempty
$\Sigma^1_3(z\oplus u)$ set, and the same argument gives
$a_z(A)\in Q(z\oplus u)$. Neither the rows nor their common member
depend on $u$. Proposition~\ref{prop:erase} now gives $a_z(A)\in Q(z)$.
As $z$ was arbitrary, $A\in\D(S)$.
\end{proof}

\section{The hierarchy theorem}\label{sec:hierarchy}

\subsection{One recursion}
The recursion does not depend on the family. Each universe $X$
uses the graph of the actual operation $\D$ of
Definition~\ref{def:D} on $\HC^X$, with its ordinal parameter. Set
\begin{equation}\label{eq:rec}
 W_0=\varnothing,\qquad W_{\xi+1}=\D(W_\xi),\qquad
 W_\lambda=\bigcup_{\xi<\lambda}W_\xi\quad(\lambda\text{ a nonzero limit}).
\end{equation}

\begin{lemma}\label{lem:rec}
The recursion exists through $\Omega_1$, with $W_\xi\in\HC^V$
for $\xi<\Omega_1$. For every universe $X$,
\[
     W_\xi\in\HC^X\quad(\xi<\theta_X),\qquad
     W_\xi\in X\text{ and is ordinal definable there}\quad(\xi\leq\theta_X).
\]
\end{lemma}

\begin{proof}
In $V$ use Proposition~\ref{prop:operation} at successors and
countable unions at countable limits. In $X$ recurse with the
actual graph given by that proposition, using $\varnothing$ as default outside its domain. At successors below $\theta_X$ the result is
internally hereditarily countable. At a nonzero limit below
$\theta_X$ the preceding sequence belongs to $X$ and has countable
length there. Countable choice in $X$ gives enumerations of the
countably many transitive closures, so the union is again hereditarily
countable. The default is never used. At $\theta_X$ only the union
is needed. Uniqueness of recursion gives agreement with $V$ at
each stage. The ordinal parameter for the graph and the stage
suffice for ordinal definability in $X$.
\end{proof}

\subsection{The rank calculation}
First take just the interpretations of $F$ as in
Theorem~\ref{thm:subsets}, and put $\rho=\min_{b\in F}\theta_b$.
We claim that
\begin{equation}\label{eq:ranks}
                 W_\xi=\bigcap_{b\in F} V_\xi^{Y_b}
                                  \qquad(\xi\leq\rho).
\end{equation}
The zero stage is immediate. Suppose the equality holds at $\xi<\rho$.
A set in every $V_{\xi+1}^{Y_b}$ is a subset of $W_\xi$ belonging
to every $Y_b$. We can apply \eqref{eq:common} to $W_\xi$ by
Lemma~\ref{lem:rec}. Conversely every member of $\D(W_\xi)$ is
such a subset and so lies in each $V_{\xi+1}^{Y_b}$. At a nonzero
limit the rank of a common set is absolute, so its rank plus one
provides a single earlier stage valid in every interpretation.
This proves \eqref{eq:ranks}.

Given $\eta<\Omega_1$, apply \eqref{eq:ranks} to $F_{\geq\eta+1}$.
Up to $\eta$ each level is an intersection of transitive sets
and has precisely the ordinals below its index. Intersecting
\eqref{eq:ranks} with $V_\xi$ for $\xi$ below that index gives
$W_\xi$, since all ranks are absolute. Taking the union at $\Omega_1$ gives
\begin{equation}\label{eq:cut}
       W_\eta\cap\Ord=\eta,\qquad W_\xi=W_\eta\cap V_\xi
                    \quad(\xi<\eta\leq\Omega_1).
\end{equation}
The ordinal assertion also holds at zero.

\begin{proof}[Proof of Theorem~\ref{thm:intersection}]
Let $\A$ contain the interpretations of $F$ and let
$\theta=\min_{X\in\A}\theta_X$. Then $\theta\leq\rho<\Omega_1$.
By \eqref{eq:ranks} the intersection of the $V_\theta^X$ is
contained in $W_\theta$. Conversely each $X\in\A$ contains
$W_\theta$ by Lemma~\ref{lem:rec} and each element of this level has rank below
$\theta$ by \eqref{eq:cut}. In fact $W_\theta\subseteq\HC^X$:
$\theta$ is a limit ordinal and each element lies in an earlier
hereditarily countable level. Finally a common hereditarily
countable set has rank below $\theta$, as seen in a member attaining
the minimum. Its rank is the same in every $X\in\A$, so it
belongs to every $V_\theta^X$. This proves both equalities.
\end{proof}

For the interpretations of a nonempty $F_{=\delta}$ alone we
have $\theta=\rho=\delta$. Hence
\[
             \bigcap_{b\in F_{=\delta}}\HC^{Y_b}=W_\delta .
\]
If we add other universes, $\rho$ stays fixed but $\theta$ may
decrease.

\subsection{Separation and replacement}
For separation and replacement we use the fact that the
intersection itself belongs to each universe. In any $X$ attaining the minimum height, the
intersection is uncountable in $X$, since
$W_\theta\cap\Ord=\theta=\omega_1^X$ by \eqref{eq:cut}.

\begin{proposition}\label{prop:zf}
Under the hypotheses of Theorem~\ref{thm:intersection}, let
$M=W_\theta$. For any fixed finite list of relations on $M$
belonging as sets to every $X\in\A$, $M$ satisfies $\ZF$ with
separation and replacement in the expanded language.
\end{proposition}

\begin{proof}
Transitivity gives extensionality and foundation. The empty set
and $\omega$ are hereditarily countable in every universe. For $x,y\in M$, so are $\{x,y\}$ and $\bigcup x$.
For $t\in M$, each $X$ forms $\{a\in M:a\subseteq t\}$ from
$M,t$. This set is a subset of $W_{\rank(t)+1}$ by \eqref{eq:cut}.
The latter level belongs to $\HC^X$ since $\rank(t)+1<\theta$.
Thus the internal power set belongs to every $\HC^X$, hence to $M$.

All the universes evaluate formulas in the same expanded structure,
with the same domain and relations. They agree on standard syntax
and finite assignments, so satisfaction for this structure is absolute
between them. Separation on a member of $M$
therefore gives a common subset, hereditarily countable everywhere.
For replacement, the range of a function defined on such a member
is the same set in each $X$. In each it is at most countable
and consists of hereditarily countable sets. By countable choice
its transitive closure is at most countable there. The intersection
formula again puts the~range~in~$M$.
\end{proof}

\begin{corollary}\label{cor:actual}
Let $\theta<\Omega_1$ be realized by $X_*$ and $M=W_\theta$.
Then $M$ is an externally countable transitive model of $\ZF$, and
\[
                   \Pow^M(\alpha)=\D(\alpha)\qquad(\alpha<\theta).
\]
Every relation as in Lemma~\ref{lem:hc-trace}, restricted to $M$,
can be used in separation and replacement in $M$. This restriction
is ordinal definable in every $X$ with $\theta_X\geq\theta$.
\end{corollary}

\begin{proof}
Take $X_*$ together with all interpretations of $F_{\geq\theta}$.
This family has minimum $\theta$ even if $X_*$ is not coded.
Theorem~\ref{thm:intersection} and Proposition~\ref{prop:zf} apply.
By \eqref{eq:common} the subsets of $\alpha$ common to the tail
are precisely $\D(\alpha)$. Proposition~\ref{prop:operation}
puts these subsets in $\HC^{X_*}$ as well. This proves the equality.
Finally $M$ is ordinal definable in each indicated $X$ by
Lemma~\ref{lem:rec} and $M\subseteq\HC^X$. Apply
Lemma~\ref{lem:hc-trace}, restrict to $M$, and use
Proposition~\ref{prop:zf}. Countability in $V$ follows from
$\theta<\Omega_1$ and Lemma~\ref{lem:rec}.
\end{proof}

\subsection{Finitely many ordinal parameters}
In the fixed-height case we used every code of one ordinal.
The same argument allows us to prescribe several ordinals at
once, provided we can vary their codes independently.

\Needspace{13\baselineskip}
\begin{corollary}\label{cor:parameters}
Fix $m<\omega$ and ordinals $\gamma_i<\Omega_1$ for $i<m$,
allowing zeros and repetitions. Let $T'$ be $T$ or another
computably enumerable theory with the same decoding properties,
as in Section~\ref{sec:presentations}. The supply hypothesis
\eqref{eq:supply} still concerns $T$. Suppose a lightface
$\Sigma^1_3$ formula $R$ defines the same nonempty family
\[
     F=\{b:G_{T'}(b)\land R(b,\vec u)\}
     \qquad\text{for every }\vec u\in\prod_{i<m}\WO_{\gamma_i}.
\]
Let $\A$ be a family of universes containing all interpretations
$Y_b$ for $b\in F$. Then, for $\theta=\min_{X\in\A}\theta_X$,
\[
           \bigcap_{X\in\A}\HC^X
              =\bigcap_{X\in\A}V_\theta^X=W_\theta .
\]
\end{corollary}

\begin{proof}
Use the lists in the proof of Theorem~\ref{thm:subsets}.
Let $S$ be hereditarily countable in every $Y_b$ for $b\in F$
and let $A\subseteq S$ belong to all these interpretations.
Fix any external presentation $z$ of $S$. Put $t_0=z$ and
$t_{i+1}=t_i\oplus u_i$. For each tuple of codes we can recover
$z$ and all the $u_i$ recursively from $t_m$. Thus the pairs
$(b,q)$ with $b\in F$ and $q$ a match for $z$ form a nonempty
$\Sigma^1_3(t_m)$ set:
$G_{T'}$ is $\Pi^1_2$, matching is arithmetic, and every $b\in F$
admits a match in $V$. We need neither $z$ nor the $u_i$ in $Y_b$.
In the list for $(b,q)$ the address of $A$ gives
the row $a_z(A)$, since $q$ matches nodes by their collapse values.
Neither the arithmetic rule for the rows nor this common real
depends on the ordinal codes. Lemma~\ref{lem:lists} and
Theorem~\ref{thm:reals} give $a_z(A)\in Q(t_m)$.

For $i<m$, suppose $a_z(A)\in Q(t_{i+1})$ for every prefix of length
$i+1$. Fix the first $i$ codes. We may use every code of the
next ordinal, since neither the family nor the common subset
changes with the code. By Proposition~\ref{prop:erase},
\[
         a_z(A)\in\bigcap_{u_i\in\WO_{\gamma_i}}Q(t_i\oplus u_i)
                 =Q(t_i).
\]
Descending to $i=0$ gives $a_z(A)\in Q(z)$, already the conclusion
when $m=0$. Since $z$ was arbitrary, $A\in\D(S)$.
The converse follows from Proposition~\ref{prop:operation}.

Thus \eqref{eq:common} holds for $F$. The proof of
\eqref{eq:ranks} applies up to $\rho=\min_{b\in F}\theta_b$:
Lemma~\ref{lem:rec} supplies the required hereditary countability
at each $\xi<\rho$, and ranks are absolute at limits.
Since $\theta\leq\rho$, the proof of
Theorem~\ref{thm:intersection} now gives both equalities.
\end{proof}

\Needspace{15\baselineskip}
\smallskip\noindent\emph{Fixing the first two uncountable cardinals.}
Choose a passing diagram $b_*$ for $T$ by \eqref{eq:supply} and
put $\delta=\omega_1^{Y_{b_*}}$ and $\eta=\omega_2^{Y_{b_*}}$.
Both ordinals are countable in $V$. Indeed, for any passing $b$,
the zero table gives an empty-support address for each ordinal
uniquely defined in $Y_b$ by a fixed parameter-free formula.
The ordinal is below $c_0$. As in Section~\ref{sec:diagrams},
the predecessor order of its representative in $L_b$ has that
order type and is arithmetic in $b$.

For any codes of $\delta$ and $\eta$, ask for isomorphisms onto
the two corresponding predecessor orders. This is a lightface
$\Sigma^1_1$ test on $b$ and the codes: the maps are reals and
the isomorphism checks are arithmetic. Among passing diagrams it
selects precisely those with the two specified values.
This family contains $b_*$ and has minimum height $\delta$,
as does $F_{=\delta}$. By Corollary~\ref{cor:parameters} and
Theorem~\ref{thm:intersection},
\[
      \bigcap_{\substack{b\in F_{=\delta}\\ \omega_2^{Y_b}=\eta}}
              \HC^{Y_b}
       =W_\delta=\bigcap_{b\in F_{=\delta}}\HC^{Y_b}.
\]

\Needspace{9\baselineskip}
\section{Names for subsets of ordinals}\label{sec:names}

Throughout this section and the next, fix a universe $X_*$ with
$\theta=\theta_{X_*}<\Omega_1$ and put $M=W_\theta$. For
$\alpha<\theta$ we describe each $A\in\Pow^M(\alpha)$ by a
finite tuple of ordinals below $\theta$, called a name for $A$.
For infinite $\alpha$ we use two enumerations, one of $\alpha$
and one of a bound on a norm. Neither enumeration occurs in the
name. The bound $\theta$ suffices for choice. For GCH we need a sharper
estimate for the ordinal used to bound the norm.

\subsection{Ranks in a fixed section}
For $w\in\WO$ form the presentation of $|w|$ with nodes $2i$ for
$i\in\dom(w)$, ordered by $w$, and a root $1$ above them all.
Denote this code by $z(w)$. Define
\[
     H(w,a)\quad\Longleftrightarrow\quad
       w\in\WO,\quad a\subseteq\dom(w),\quad
       K(z(w),\{2i:i\in a\}).
\]
In particular the definition contains no code for a threshold.
The relation is lightface $\Pi^1_3$ and each $H_w$ is bounded
at $w$: $z(w)$ and $w$ are arithmetically interconvertible, and
the inverse change of coordinates can be made in the matrix
over $K_{z(w)}$. Thus $H_w$ is at most countable in $V$ and
belongs as an at most countable set to every universe containing
$w$, by \eqref{eq:supply} and Proposition~\ref{prop:count}.

Use \eqref{eq:star} for this particular $H$, with position
$\nu_w(a)$ in the section $H_w$. If $w\in X$ and $a\in H_w$,
then $a\in X$ and
\begin{equation}\label{eq:rankabs}
       \nu_w(a)=\nu_w^X(a)<\theta_X .
\end{equation}
Indeed $H_w\subseteq X$, and by Lemma~\ref{lem:trace} the segment
through $a$ in $H_w^X$ is exactly the actual segment, with the
same comparisons. It is countable in $X$. No countability of the
whole of $H_w^X$ is required.

\begin{lemma}\label{lem:rank}
There is a fixed $\Pi^1_3$ test $L(w,a,d)$ for
$\nu_w(a)\geq |d|$ on $a\in H_w$, $d\in\WO$. In $X$ the same
test works for the internal rank of a member of $H_w^X$ whenever
its internal segment through that member is at most countable.
In $V$, for $a\in H_w$,
\begin{enumerate}
\item $\nu_w(a)$ has a well-order code in $D(w\oplus a)$;
\item if $d\in\WO$ and $|d|\geq\nu_w(a)$, then $a\in D(w\oplus d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Listing the segment.}
Work first in either universe with the local definitions and
a countable segment through $a$. Put $r=w\oplus a$. The segment
has both a $\Pi^1_3(r)$ and a $\Sigma^1_3(r)$ definition, by
\eqref{eq:star} with $a$ as right endpoint. Write the latter as
$\exists v\,R(y,v,r)$ with $R$ in $\Pi^1_2$.

We need a single real in $D(r)$ listing the entire segment. In the game
in the proof of \cite[Lemma~5.2]{Spectra}, player I appends a nonempty
binary string and a witness bit, and player II appends a bit.
Player I wins if the resulting $y,v$ satisfy $R$. But player I has no winning strategy,
since the replies would give a continuous injection into the countable
segment. The payoff for II is $\Sigma^1_2(r)$. By determinacy and
\cite[Corollary~6E.2, first assertion]{Mos} with a dummy first
move, II has a strategy $\tau\in D(r)$ winning this game. Fix a pair $(y,v)$ satisfying $R$. As in the proof of
\cite[Lemma~5.2]{Spectra}, some finite history consistent with
$\tau,y,v$ admits no further complete round consistent with all
three. Otherwise, choosing the least such round each time would
defeat $\tau$. Fix this history and the next bit of $v$. Given
any nonempty prefix of the unused part of $y$ as I's string,
$\tau$ must reply with the opposite of the following bit of $y$.
Starting with the first unused bit, we thus compute $y$ from
$\tau$ by querying it at the same history with longer strings.

Use program indices as row numbers, keeping an index only if
the program with oracle $\tau$ is total and binary-valued. This
condition is arithmetic in $\tau$. Retain the outputs in
the segment and omit repetitions. The domain and rows of this
list, and both comparisons between its rows, are $\Delta^1_3(r)$:
on the segment the reverse strict comparison negates the weak
one, and the segment test itself is two-sided. Taking the first
index of each class strictly below $a$ gives in $D(r)$ an order
code of type $\nu_w(a)$ together with representatives. This proves
the first assertion about codes.

\smallskip\noindent\emph{Testing the lower bound.}
Ask for a real in $D(w\oplus a)$ coding an order $v\in\WO$ and
a list $(y_i:i\in\dom(v))$ such that
\[
 \begin{gathered}
        y_i\in H_w,\qquad y_i<_w^* a,\qquad |v|\geq |d|,\\
        i<_v j\ \Longrightarrow\ y_i<_w^* y_j.
 \end{gathered}
\]
The strict comparisons are $\Pi^1_3$ by \eqref{eq:star}.
The order-type inequality excludes an embedding of $v$ into
a proper initial segment of $d$. Hence \eqref{eq:lowquant}
gives a $\Pi^1_3$ test, with $d$ free, not part of the bound.
The list above supplies a witness when the rank is large enough.
Conversely the listed points increase strictly below $a$ in the
quotient, proving the bound. The empty list is allowed.

\smallskip\noindent\emph{Reading the point.}
Work now in $V$. If $|d|=\nu_w(a)$, apply \eqref{eq:basis} to
$H_w$ with the test $L(w,x,d)$. We obtain $x\in H_w\cap D(w\oplus d)$
of position at least $\nu_w(a)$. The list through $x$ belongs to
$D(w\oplus x)$ and includes $a$. Substitution gives
$a\in D(w\oplus d)$. If $|d|$ is larger, truncate at the integer
position of type $\nu_w(a)$; the truncated code is arithmetic
in $d$ with that integer fixed.
\end{proof}

\subsection{Finding a countable bound in the right universe}
Suppose $\omega\leq\alpha<\theta$ and $A\in\Pow^M(\alpha)$.
For a surjection $g:\omega\to\alpha$ let $w_g$ order the positions
of first occurrences by their values in $\alpha$, and put
\[
          a_g=\{i\in\dom(w_g):g(i)\in A\},\qquad
          f(g)=\nu_{w_g}(a_g).
\]
Indeed $a_g\in H_{w_g}$ for \emph{every} such $g$, by
Corollary~\ref{cor:actual} and the definition of $\D(\alpha)$.
The space $\alpha^\omega$ has the product of the discrete topologies.
Surjections are comeager, since the occurrence of each letter
is a dense open requirement. For $\beta<\Omega_1$ define
\[
        S_\beta=\{g\in\alpha^\omega:g\text{ is onto and } f(g)<\beta\}.
\]

\begin{lemma}\label{lem:bound}
Some infinite $\beta<\theta$ has $S_\beta$ nonmeager in $V$.
\end{lemma}

\begin{proof}
First work in $X_*$. Choose a bijection $\omega\to\alpha$
there, using the induced order on $\omega$ and the bits for $A$
as real parameters. This is possible since $A\in M\subseteq X_*$
and $\alpha<\omega_1^{X_*}$. For each of its surjections $g$, $X_*$ forms $w_g,a_g$
from $g,A$. By \eqref{eq:rankabs} the local rank formula then
gives exactly $f(g)$.
In particular all these values are countable there.

For two surjections, failure of $f(g)\leq f(h)$ is equivalent
to
\[
               \exists d\in\WO\quad f(h)<|d|\leq f(g).
\]
The equivalence uses internal countability of the ranks.
Lemma~\ref{lem:rank} expresses the two inequalities by a
$\bS^1_3$ and a $\bP^1_3$ test, respectively. Thus failure is
$\bS^1_4$. Since the pairs of surjections form a Borel set,
the weak inequality on those pairs has the Baire property by
Lemma~\ref{lem:category} with $n=3$ and complementation.
Only a $\bP^1_3$ payoff was used for this regularity assertion.

If all the internal $S_\beta$ for $\beta<\theta$ were meager,
the section of the weak inequality at each surjection $h$ on
the right would be meager: take
$\beta=f(h)+1$. Other sections are empty. Kuratowski--Ulam
\cite[Theorem~8.41(ii)]{Kechris} on
the square of this countably based space would make the comparison
and its transpose meager. They cover all pairs of surjections,
a contradiction. Enlarge the resulting $\beta$ to be infinite
if necessary.

In $X_*$ choose a code $d$ for this $\beta$. Using $d$ and
the codes for $\alpha$ and $A$, consider the $\Sigma^1_3$
condition that $g$ is onto and $\neg L(w_g,a_g,d)$ holds.
By Lemma~\ref{lem:rank} this condition defines $S_\beta$ both
in $X_*$ and in $V$. Lemma~\ref{lem:category} therefore gives
nonmeagerness in $V$, where the condition applies to all
surjections onto $\alpha$, including those outside $X_*$.
\end{proof}

\subsection{The name relation}
For comparison, the proof of \cite[Theorem~2.2]{Kord} uses
category on the space of enumerations of a countable ordinal.
Here the two enumerations serve different purposes: one presents
the underlying ordinal, the other a bound for the rank of the
characteristic real.

Let $\alpha$ and $\beta$ be countably infinite ordinals in $V$.
For $p\in\omega$ and $A\subseteq\alpha$ let $Z_p(\alpha,\beta,A)$ consist of the
pairs of surjections $g:\omega\to\alpha$, $u:\omega\to\beta$
such that
\[
                         E(p,w_g\oplus w_u,a_g).
\]
The graph $E$ is the one fixed in Section~\ref{sec:reals}.

\begin{definition}\label{def:name}
Write $\Nm(\alpha,\beta,p,s,t,A)$ if $s\in\alpha^{<\omega}$,
$t\in\beta^{<\omega}$ and $Z_p(\alpha,\beta,A)$ is comeager
in $[s]\times[t]$ in $V$, with the types as just specified.
For $\alpha<\omega$ require instead $\beta=0$, $s=t=\varnothing$
and let $A\subseteq\alpha$ be given by the first $\alpha$ binary
digits of the integer $p$, starting with the least significant bit.
On other inputs the relation is false.
\end{definition}

\begin{proposition}\label{prop:names}
The relation $\Nm$ is single-valued in its last argument and has
an invariant lightface $\Pi^1_3$ test on presentations of its six
arguments. Each $A\in\Pow^M(\alpha)$, $\alpha<\theta$, has a name
with $\beta<\theta$. In the infinite case any infinite countable
$\beta$ with $S_\beta$ nonmeager may be used as the second ordinal.
\end{proposition}

\begin{proof}
For finite $\alpha$ uniqueness follows from the digit convention.
Otherwise two outputs at the same first five arguments succeed
simultaneously at some pair in the rectangle, by the Baire theorem. Single-valuedness
of $E$ makes the two characteristic sets on first occurrences
identical. Surjectivity gives equality of the subsets.

To check complexity, use the predecessor nodes of the two ordinals
in the presentation as the alphabets. Types, the finite strings,
the order of the letters, and the letters belonging to $A$ are
read arithmetically. First occurrences and comparison of their
values use these alphabets, not the numerical order of the nodes.
Thus $Z_p$ is $\Pi^1_3$ in the presentation. Nonmeagerness of its
complement in the given rectangle is $\Sigma^1_3$ by
Lemma~\ref{lem:category}. Negating this gives the required test.
Changing presentation merely permutes letters and transports the
rectangle by a homeomorphism. The finite convention is arithmetic.

For existence in the infinite case, let $S_\beta$ be nonmeager. With a code for $\beta$, its definition by the negated rank test
is $\bS^1_3$, so it has the Baire property and is comeager in
some cylinder. For every $g\in S_\beta$ and every surjection
$u$ onto $\beta$, Lemma~\ref{lem:rank} gives
$a_g\in D(w_g\oplus w_u)$. Hence the union of the $Z_p$ is
comeager on the product of that cylinder and $\beta^\omega$.
Each $Z_p$ has the Baire property, so one is nonmeager there
and comeager in a smaller basic rectangle. This gives a name.
Lemma~\ref{lem:bound} gives the required $\beta<\theta$; the
finite case follows from the convention.
\end{proof}

\subsection{Choice and ordinal definability}
Put $P=\Nm\cap M^6$. By Corollary~\ref{cor:actual},
$(M,\in,P)$ satisfies $\ZF(P)$, that is, $\ZF$ with separation
and replacement for formulas using $P$. The predicate is the
restriction of \emph{external} success, not a new category
calculation in $M$.

\begin{proposition}\label{prop:choice}
The model $M$ satisfies choice, and $W_\theta\in\HOD^X$ whenever
$\theta_X\geq\theta$.
\end{proposition}

\begin{proof}
In $(M,\in,P)$, order the possible tuples $(\beta,p,s,t)$ by
coding them as finite ordinal sequences including the two lengths,
then comparing maximum entry, length and lexicographic order in
turn. Every initial segment below a given tuple is a set. For
fixed $\alpha$, Proposition~\ref{prop:names} gives a name in $M$
for each internal subset of $\alpha$, since the ordinal parameters
and their finite strings belong to $M$. Given any witness, separation
up to it gives a least name. These least names are distinct for
distinct subsets. We obtain well-orders of the power sets of all ordinals
by a single formula with $P$.

Recursively well-order $V_\gamma^M$. At zero use the empty order.
At a successor, the increasing enumeration of the preceding level
by its order type $\tau$ identifies subsets of that level with
subsets of $\tau$. Use the order just constructed. At a limit,
compare first by the earliest level containing the element and
then by the order at that level. The successor orders need not
extend one another. Replacement with $P$ gives the recursion for
each set length, and uniqueness gives agreement of these recursions.
Every set can therefore be well-ordered in $M$.

Comparing first by rank and then by the order on the next level
defines a global well-order over $(M,\in,P)$. This is a genuine
well-order externally: for each level, $M$ contains an
order isomorphism from that level with its chosen order to an ordinal,
and rank is absolute. For any indicated $X$, both $M$ and
$P$ are ordinal definable in $X$ by Lemma~\ref{lem:rec} and
Corollary~\ref{cor:actual}. Thus so is the well-order, by satisfaction
for the set structure. Each element of $M$ is definable from
its position and the ordinal parameters for the order. Transitivity
now gives $M\in\HOD^X$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Full elementarity}
\begin{proposition}\label{prop:reflection}
For every $\eta<\theta$ there is a $\xi$ with $\eta<\xi<\theta$
such that
\[
    (W_\xi,\in,P\cap W_\xi^6)\prec(M,\in,P).
\]
\end{proposition}

\begin{proof}
Let $S$ be the satisfaction relation of $(M,\in,P)$, using finite
assignments. Every member of the family in Corollary~\ref{cor:actual}
has $M$ and $P$ and computes the same $S$ by set recursion. The
formula codes and finite assignments are in $M$. Thus
Proposition~\ref{prop:zf} gives $\ZF(P,S)$ for the expansion.
The predicate $S$ concerns the language without $S$.

Start with $\xi_0=\eta+1$. At stage $n$ consider all existential
formulas in the language of $(M,\in,P)$ with a finite assignment
from $V_{\xi_n}^M$. For each true
instance take the least rank in $M$ of a witness, using $S$.
Replacement with $S$ gives the set $B_n$ of these ranks.
Put $\xi_{n+1}=\sup(B_n\cup\{\xi_n\})+1$. Replacement with
$S$ also collects the entire $\omega$-sequence in $M$. Hence
$\xi=\sup_n\xi_n<\theta$, a bound not justified by countability
in $V$ alone. Every finite tuple from $V_\xi^M$ occurs at some
step, and each true existential instance has a witness by the
next step. The Tarski--Vaught test \cite[Proposition~2.3.5]{Marker}
gives elementarity, with
$V_\xi^M=W_\xi$ by \eqref{eq:cut}.
\end{proof}

\section{The successor bound and the internal well-order}\label{sec:successor}

Let $\alpha$ be an infinite cardinal of $M$ and put
$\kappa=(\alpha^+)^M$. A second ordinal below $\theta$ sufficed for choice.
For each subset of $\alpha$ in $M$ we now seek a name with
second ordinal below $\kappa$. We use a collapse to find such
names and count them in $M$ to prove GCH. A second collapse
argument defines the name relation itself.

\subsection{Reading forcing names for reals on a comeager set}
Use $\PP=\alpha^{<\omega}$ in $M$, ordered by extension, longer
conditions being stronger. For $g\in\alpha^\omega$ use the filter
of its prefixes. In $V$, the sequences $g$ whose prefix filters are $M$-generic
form a comeager subset of $\alpha^\omega$. Indeed,
each dense set in $M$ gives a dense open union of cylinders and
$M$ is countable in $V$. Every such $g$ is onto since the requirement
to use any particular letter belongs to $M$.

By Proposition~\ref{prop:choice}, $M$ is a transitive set model
of $\ZFC$. The generic model and forcing theorems
\cite[Theorems~14.5 and 14.6]{Jech} apply; in particular $M[g]$
is a transitive model of $\ZFC$ with the same ordinals as $M$.
In $M$ the forcing has size $\alpha$, so it has the $\kappa$-chain~condition. Since $\kappa$ is regular there, it remains a regular
cardinal by \cite[Theorem~15.3]{Jech}. Every smaller ordinal has
ground cardinality at most $\alpha$ and becomes at most countable.
Consequently
\begin{equation}\label{eq:successor}
                         \omega_1^{M[g]}=\kappa.
\end{equation}

We name reals in the extension bit by bit. For $C\in M$
with $C\subseteq\omega\times\PP$, put
\[
         x_C(g)(n)=1\quad\Longleftrightarrow\quad
                \exists m\ ((n,g\upharpoonright m)\in C).
\]
These reals exhaust $\R^{M[g]}$ for generic $g$. Indeed, for a
name for a subset of $\omega$, take the pairs $(n,s)$ for which
$s$ forces membership of $\check n$ in the name, using definability
of forcing in $M$ and the truth lemma. Conversely the displayed
definition uses only $C,g$.

Fix a lightface $\Pi^1_3$ predicate $U(r,k)$ universal for
$\Pi^1_3$ predicates with real input and integer argument, pairing
the predicate index and argument in $k$
\cite[Theorem~3F.6]{Mos}. Write $U_r=\{k:U(r,k)\}$, computed
in $V$.

\begin{lemma}\label{lem:generic}
There is a comeager set $G\subseteq\alpha^\omega$ consisting
of $M$-generic sequences such that for every $g\in G$ and every
$r\in\R^{M[g]}$,
\[
                    U_r\in M[g]\qquad\text{and}\qquad
                    D(r)\subseteq M[g].
\]
\end{lemma}

\begin{proof}
In $V$ consider the relation
\[
     R(\alpha,C,k,s)\quad\Longleftrightarrow\quad
            \{g:U(x_C(g),k)\}\text{ is comeager in }[s].
\]
Use it for arbitrary infinite countable ordinals $\alpha$ and
correctly typed $C,k,s$, taking it to be false otherwise.
This is an invariant lightface $\Pi^1_3$ test on presentations.
Indeed, read the letters from the nodes of $\alpha$. Checking
a proposed finite prefix against the pairs in $C$ takes only
integer quantifiers, so the bits of $x_C(g)$ are arithmetic
in $g$ and the presentation. Apply Lemma~\ref{lem:category} to
nonmeagerness of the complement, then negate. A change of letters
transports both $C$ and the cylinder, leaving the result unchanged.
No test of cardinality in $M$ enters this definition.

By Corollary~\ref{cor:actual}, separation with the actual restriction
of $R$ gives
\[
                C^*=\{(k,s)\in\omega\times\PP:R(\alpha,C,k,s)\}
                     \in M .
\]
For each $k$ the set in the definition of $R$ has the Baire
property. It differs from the union of the basic cylinders on which
it is comeager by a meager set. Outside that exceptional set
the two reals below agree at bit $k$. Intersecting over $k$, we
obtain, for comeagerly many $g$,
\begin{equation}\label{eq:read}
                     x_{C^*}(g)=U_{x_C(g)} .
\end{equation}
Since $M$ is countable in $V$, we can intersect these
comeager sets over all $C$ in $M$ of the specified type and
restrict to the comeager set of generic sequences. Now \eqref{eq:read} applies to every real of $M[g]$, because
each is read from such a $C$. Every member of $D(r)$ is recursive
in $U_r$ by fixing an index for its bit predicate. This proves
both assertions.
\end{proof}

The lemma puts the actual set of bits in $M[g]$ for a comeager
set of generics. We need neither correctness of the internal
evaluation of the formula nor a conclusion for every generic $g$.

\Needspace{22\baselineskip}
\subsection{Counting the names}
\begin{proof}[Proof of GCH in Theorem~\ref{thm:structure}]
Fix $A\in\Pow^M(\alpha)$. Take $g$ in the comeager set of Lemma~\ref{lem:generic}.
Since $g,A\in M[g]$, we have $r=w_g\oplus a_g\in M[g]$. In $V$,
Lemma~\ref{lem:rank} gives a code of $f(g)$ in $D(r)$. It thus
belongs to $M[g]$, where its order type is the same. By
\eqref{eq:successor}, $f(g)<\kappa$.

As an infinite cardinal of $M$, $\kappa$ is a limit ordinal.
It is countable in $V$ because $\kappa<\theta<\Omega_1$.
Hence the union of the $S_\beta$ for $\omega\leq\beta<\kappa$
contains a comeager set, so some such $S_\beta$ is nonmeager.
By Proposition~\ref{prop:names}, $A$ has a name with $\beta<\kappa$.
This holds for every internal subset of $\alpha$.

In $M$ the set
\[
      \{(\beta,p,s,t):\beta<\kappa,\ p\in\omega,\
                  s\in\alpha^{<\omega},\ t\in\beta^{<\omega}\}
\]
has size at most $\kappa$ by infinite cardinal arithmetic.
Using $P$ as in Proposition~\ref{prop:choice}, take the least
name in this set for each member of $\Pow^M(\alpha)$. Replacement
with $P$ puts the injection itself in $M$. Thus $M$ satisfies
$2^\alpha\leq\alpha^+$, and Cantor's theorem gives equality.
Together with Propositions~\ref{prop:choice} and
\ref{prop:reflection}, this proves all the assertions except
the internal statement $V=\HOD$.
\end{proof}

\subsection{The internal well-order}\label{sec:internal}

So far we have used the true name relation $P=\Nm\cap M^6$
as an extra predicate. We will define it in $M$ using only
membership. The obstacle is that a set in $M$ may have a
presentation in $V$ but none in $M$, as happens for $\omega_1^M$.
Forcing adds a presentation. The name test depends only on
the tuple presented. We exploit this invariance to decide the
test in the ground model.
On a comeager set of generics, Lemma~\ref{lem:generic} supplies the witnesses needed
for the following translation in the extension.

\begin{lemma}\label{lem:translation}
For each lightface $\Pi^1_3$ test $B(v)$ there is a fixed
$\Sigma^1_3$ formula $\Phi(r)$ with the following property.
Let $N$ be a transitive set model of $\ZFC$ with
$D(z)\subseteq\R^N$ for every $z\in\R^N$. If $r=u\oplus v\in\R^N$
and $\R^N\subseteq Q(r)$, then
\[
                  N\models\Phi(r)\quad\Longleftrightarrow\quad B^V(v).
\]
\end{lemma}

\begin{proof}
In $V$ take the odd bits of $r$ as input to $B$.
We use the strong Spector--Gandy theorem of J.~R. Moschovakis and
Y.~N. Moschovakis \cite[Main Theorem, Equation~(12)]{MM}
with $n=1$, for which $\Det(\bS^1_2)$ suffices. The index
$\varepsilon$ in that equation can be chosen recursive since the test
is lightface. We regard binary
inputs as elements of Baire space, reject nonbinary inputs and
code Baire space witnesses by their graphs. These effective
changes preserve the pointclasses and the relative complexity
of the witnesses. The restricted existential clause gives a
lightface $\Pi^1_2$ relation $R$ such that
\[
  B^V(v)\ \Longleftrightarrow\
  \exists y\in D(r)\ R(r,y)
  \ \Longleftrightarrow\
  \exists y\in Q(r)\ R(r,y).
\]
Indeed, $D(r)\subseteq Q(r)$ by Lemma~\ref{lem:trace} on the
integers and \eqref{eq:Q}. In the other direction use
\eqref{eq:basis} for $Q(r)$ with parameter $r$ and a recursive
dummy input.

For real parameters in $N$, the $\Pi^1_2$ tests agree between
$N$ and $V$. To see this, pack the parameters into $z$.
Every nonempty $\Sigma^1_2(z)$ set of reals in $V$ contains a
$\Delta^1_2(z)$ real by \cite[Theorem~4E.5]{Mos}, hence a real
in $N$. Applied to arithmetic sets of counterexamples this gives
agreement on $\Pi^1_1$ tests. Applied to the $\Pi^1_1(z)$ set of
witnesses for a $\Sigma^1_2(z)$ assertion it gives agreement at
the next level, using the first step also for witnesses from $N$.
Since $D(r)\subseteq\R^N\subseteq Q(r)$ and the test $R$ agrees
on these internal inputs, we may take $\Phi(r)$ to be
$\exists y\,R(r,y)$.
\end{proof}

For the name test, changing the presentation leaves the answer
unchanged. We now prove the decision result for any test as in
the lemma with this invariance property.

\Needspace{10\baselineskip}
\begin{proposition}[Invariant tests on presentations]\label{prop:internal}
Let $B(v)$ be a lightface $\Pi^1_3$ test which in $V$ gives the
same answer on any two presentations of the same set.
Write $\widehat B^V(a)$ for $B^V(v)$ on any presentation $v$
of $a\in\HC^V$. There are two parameter-free $\Sigma_2$ formulas
$\psi_B^+,\psi_B^-$ in the language of membership, depending only
on $B$, such that whenever $\theta<\Omega_1$ is realized and
$M=W_\theta$,
\[
     \widehat B^V(a)
     \quad\Longleftrightarrow\quad M\models\psi_B^+(a)
     \quad\Longleftrightarrow\quad M\models\neg\psi_B^-(a)
     \qquad(a\in M).
\]
In particular, $P$ and its complement in $M^6$ each have such
a definition.
\end{proposition}

\begin{proof}
Take $\Phi$ from Lemma~\ref{lem:translation} for $B$ and fix $a\in M$.
By Corollary~\ref{cor:actual}, $M$ is transitive and countable in $V$,
so $a\in\HC^V$.

\smallskip\noindent\emph{Two reals from one enumeration.}
In $M$ choose an infinite ordinal $\lambda$ and a surjection
$e:\lambda\to S$, where $S$ is the transitive closure of $\{a\}$.
Choice is available by Proposition~\ref{prop:choice}.
Use $\PP_\lambda=\lambda^{<\omega}$ as in Section~\ref{sec:successor}.
For an $M$-generic $g:\omega\to\lambda$ put
\[
       u_g=\{\langle i,j\rangle:g(i)<g(j)\},\qquad r_g=u_g\oplus v_g,
\]
where $\langle i,j\rangle$ denotes a fixed recursive pairing
of integers. To form $v_g$, restrict the surjection $e\circ g$
to the first occurrence of each value. The restriction is a
bijection onto $S$. Pull back the membership relation on $S$
along this bijection and mark the position of $a$ as root.
Since every member of $S$ is reachable from $a$, this presents
$a$, and $r_g\in M[g]$.

The presentation $v_g$ uses only the first occurrence of each
value of $e\circ g$. The code $u_g$ compares the values of $g$
at all positions, so it determines the entire sequence $g$.
We claim that
\begin{equation}\label{eq:upper-domain}
                 \R^{M[g]}\subseteq Q(u_g)=Q(r_g).
\end{equation}
An interpretation $Y_b$ containing $u_g$ recovers both $\lambda$
and $g$: identify positions incomparable in the strict comparison
and collapse the resulting quotient order. The position of the
class of $i$ in this order is $g(i)$. Thus $\lambda<\theta_b$.
Every real of $M[g]$ is read from $g$ by a set
$C\subseteq\omega\times\PP_\lambda$ in $M$ as in
Section~\ref{sec:successor}. Each string is a set of ordered
pairs from $\omega\times\lambda$, so forming $C$ adds only
a fixed finite number of ranks above $\lambda$. Thus
$\rank(C)<\lambda+\omega<\min(\theta,\theta_b)$.
By \eqref{eq:cut} and Lemma~\ref{lem:rec},
$C\in W_{\lambda+\omega}\subseteq Y_b$. Hence $Y_b$ reads that
real, whether or not $g$ is generic over $Y_b$. In particular
$Y_b$ contains $r_g$, and conversely $r_g$ gives $u_g$.
This proves \eqref{eq:upper-domain} by \eqref{eq:Q}.

\smallskip\noindent\emph{Deciding the test.}
The proof of Lemma~\ref{lem:generic} works for any infinite
ordinal $\lambda$ of $M$. It uses separation from
Corollary~\ref{cor:actual} to form $C^*$ for each bit name $C$,
not the successor computation \eqref{eq:successor}.
Since $M$ is countable in $V$, \eqref{eq:read} holds on one
comeager set of generics simultaneously for all bit names in $M$.
These names exhaust the reals of $M[g]$, so for each such $g$
we have $D(z)\subseteq\R^{M[g]}$ for every $z\in\R^{M[g]}$.
For these $g$, apply
Lemma~\ref{lem:translation} with $N=M[g]$ and use
\eqref{eq:upper-domain} to obtain
\[
      M[g]\models\Phi(r_g)
          \quad\Longleftrightarrow\quad B^V(v_g)
          \quad\Longleftrightarrow\quad \widehat B^V(a).
\]
By invariance the answer depends only on $a$, not on $g,\lambda,e$.
Let $\dot r$ be the name for $r_g$ given by the two codes.
Every cylinder meets the comeager set, so no condition can
force the opposite answer. Thus by \cite[Theorems~14.6 and~14.7]{Jech}
the empty condition in $M$ forces $\Phi(\dot r)$ if
$\widehat B^V(a)$ holds and forces its negation otherwise.

\smallskip\noindent\emph{Complexity of the decision.}
We describe the computation inside $M$. For $U\subseteq\PP_\lambda$, let
$d(U)$ consist of the conditions below which $U$ is dense. Thus
\[
  d(U)=\{q\in\PP_\lambda:\forall q'\leq q\
                        \exists q''\leq q'\ (q''\in U)\}.
\]
Tabulate the conditions forcing each subformula of the fixed
second-order arithmetic formula $\Phi$, with integers as number
assignments and members of
$\mathcal C=\Pow(\omega\times\PP_\lambda)$ as real assignments.
Use only bit tests for real variables. For bit $n$ of $x_C$, use
$d(U)$ where $U$ consists of strings with a prefix $s$ such that
$(n,s)\in C$. For a bit of $\dot r$ take $d(U)$ with $U$ the strings
already witnessing that bit: comparison, first occurrence, membership and the root
mark are determined on sufficiently long finite strings.
Arithmetic atoms on integers use the full or empty set of conditions.

Conjunction takes intersections, negation takes the conditions
with no extension in the given set, and existential quantification
takes $d$ of the union over the possible assignments.
These are the clauses of \cite[Theorem~14.7]{Jech} with real
names restricted to $\mathcal C$. This restriction suffices:
if the existential formula holds in $M[g]$, write a witness as
$x_C(g)$ and apply the truth lemma to obtain a prefix forcing
the formula with that name. Since in $V$ we can take a generic
through any extension of a condition, this gives the required
density below every condition forcing the existential formula.
The converse follows by genericity.

Existentially supply $\omega$ with its arithmetic, the finite
iterations of union starting from $\{a\}$ and their union $S$,
the data $\lambda,e,\PP_\lambda,\mathcal C$, the assignment
domains and the table. The least nonzero limit ordinal and
the recursion equations for arithmetic are bounded checks.
For strings check finite function format, the empty string and
closure under appending each letter; finite products for assignments
are checked in both directions. All the table clauses are now
bounded. For $\mathcal C$, check the type of every member and
use one universal block to exclude an omitted subset of
$\omega\times\PP_\lambda$. Let $\psi_B^+(a)$ and $\psi_B^-(a)$ ask for
such data with final value $\PP_\lambda$ and $\varnothing$,
respectively. Both are $\Sigma_2$ with only $a$ free, since $B$
enters through the fixed formula $\Phi$. The recursion determines
the table for each $\lambda,e$, and all choices give the same
decision. Thus exactly one formula holds, as claimed.

\smallskip\noindent\emph{Application to names.}
For $a=(\alpha,\beta,p,s,t,A)$ use the invariant test of
Proposition~\ref{prop:names}. It includes the finite case of Definition~\ref{def:name}
and rejects ill-typed tuples. Rejecting presentations of sets
that are not six-tuples is arithmetic. In each existential block
supply the tuple and its intermediate pairs. Bounded checks of
singletons and unordered pairs determine the tuple uniquely.
This gives $\Sigma_2$ definitions of $P$ and $M^6\setminus P$
in six free variables.
\end{proof}

For an invariant lightface $\Sigma^1_3$ test, apply the proposition
to its negation and interchange the two formulas.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:structure}]
Substitute the definition from Proposition~\ref{prop:internal}
for $P$ in the proof of Proposition~\ref{prop:choice}. Fix the
coding of $(\beta,p,s,t)$ there by listing $\beta,p$, the two
lengths, and then the entries of $s$ followed by those of $t$.
Thus a single parameter-free formula defines the rank-first
global well-order in $M$. The predecessors of $x$ form a set
in $M$ by separation on $V_{\rank(x)+1}^M$. Their order type
therefore gives an ordinal from which the formula uniquely
defines $x$ in $M$. By \cite[Theorem~V.2.2]{Kunen} applied
inside $M$, every set in $M$ is ordinal definable there. This
gives $M\models V=\HOD$.
\end{proof}

\Needspace{13\baselineskip}
To compare a particular forcing computation in two levels, it
suffices that they have the same input data and the same sets
of bit names and conditions. This lets us use a different
realized height for each computation.

\begin{corollary}\label{cor:coherent}
If $\eta\leq\Omega_1$ and $W_\eta\models\ZF$, then
\[
                    W_\eta\models\ZFC+\GCH+(V=\HOD).
\]
On all these levels the same two parameter-free $\Sigma_2$
formulas define a strict global well-order and its complement.
The predecessors of each element form a set in that level.
The order on a smaller such level is an initial segment of
the order on a larger one.
\end{corollary}

\begin{proof}
Put $N=W_\eta$. By \eqref{eq:supply} the countable
realized heights are unbounded in $\Omega_1$. For $x\in N$,
choose such a height above $\rank(x)+\omega$. A well-order
of $x$ in that level is a true well-order, since that level contains an
order isomorphism from the well-ordered set onto an ordinal. The ordering relation on $x$
has rank below $\rank(x)+\omega$,
which is below $\eta$ by $\ZF$ in $N$. Thus \eqref{eq:cut} puts
the well-order in $N$, proving choice there.

\smallskip\noindent\emph{The same decision.}
For a tuple $a$ in $N$ choose $\lambda,e$ there as in
Proposition~\ref{prop:internal}. Choose a countable realized
height above the ranks of these data and above the bound
$\lambda+\omega\cdot 2$. It is this bound, not necessarily the
chosen height, that lies below $\eta$, since $N$ satisfies
$\ZF$ and contains $\lambda$.
In both levels the finite strings are
the same, and the sets of bit names are identical: each individual
name has rank below $\lambda+\omega$, so \eqref{eq:cut} applies
in both directions. The same holds for subsets of $\PP_\lambda$.
Consequently the two tables agree by induction on the subformulas,
starting with the same finite tests. This works for every choice
of the data in $N$. Hence the two formulas obtained for the name
test in Proposition~\ref{prop:internal} define $\Nm\cap N^6$ and
its complement there, even if $\eta=\Omega_1$.

\smallskip\noindent\emph{Names inside the level.}
Let $\alpha$ be any infinite ordinal of $N$ and set
$\kappa=(|\alpha|^+)^N$. First observe that the bound
$\beta<(|\alpha|^+)^M$ in the proof of GCH holds in any
countable realized level $M$ containing $\alpha$, even when
$\alpha$ is not a cardinal there. Use $\alpha^{<\omega}$ itself:
its size in $M$ is $|\alpha|^M$, strictly below the regular
cardinal $(|\alpha|^+)^M$. Thus the forcing satisfies the chain
condition at that successor and preserves it by
\cite[Theorem~15.3]{Jech}. The generic enumeration makes
every smaller ordinal countable. Fix any $A\in\Pow^M(\alpha)$
and form $f$ from $A$ as in Section~\ref{sec:names}. The proof using
Lemmas~\ref{lem:generic} and~\ref{lem:rank} now bounds $f(g)$
below that successor on a comeager set. As before, countability
of the successor in $V$ and Proposition~\ref{prop:names} give
a name with the required bound.

Choose $M$ of realized countable height above $\kappa+\omega$.
Then $M$ and $N$ agree on the successor in question: bijections between ordinals
at most $\kappa$ have rank below $\kappa+\omega$. Likewise they
share the subsets of $\alpha$ and all name tuples with second
ordinal below $\kappa$. By the preceding decision argument they
agree on the name test. Thus every subset of $\alpha$ in $N$ has
a name in $N$ below that bound. The finite convention needs no
transfer. Counting the bounded names in $N$ as in the proof of
GCH gives $\GCH$ there.

\smallskip\noindent\emph{Agreement of the orders.}
With names available in $N$, the construction in
Proposition~\ref{prop:choice} and the proof of
Theorem~\ref{thm:structure} give the same parameter-free rule
for a global well-order in $N$, and hence $N\models V=\HOD$.
For two such levels, fix $\alpha$ and $A\subseteq\alpha$ in
the smaller level. Let $c$ code the least name of $A$ there.
Any candidate in the larger level preceding $c$ for this same
$\alpha$ has all entries bounded by the largest entry of $c$.
It therefore belongs to the smaller level, where the name test
gives the same answer. Thus
the least names agree. By induction on the common ranks, both
levels use the same sets, level orders and increasing enumerations
in the recursion. The final comparison by rank first makes the
smaller domain an initial segment.

\smallskip\noindent\emph{Complexity of the order.}
To compare $x,y$, supply a record through the successor of the
larger rank. Give the cumulative levels, their orders and ordinal
isomorphisms, and at every successor step the subsets of the
preceding order type and their least names. Check the level
recursion by bounded quantifiers except for a universal check
that no subset is omitted at a successor. First appearances
determine ranks and the groups at limit stages. The enumeration
maps and comparisons can all be checked on the supplied sets.

For each proposed least name include all earlier candidates of
the correct format for the same base ordinal. This is a bounded check using the finite
strings over the maximum entry plus one, verified as in
Proposition~\ref{prop:internal}. Use the positive $\Sigma_2$
test for the proposed name and the negative one for every earlier
candidate. These set-many tests can be verified with one
existential block followed by one universal block: collect the
least possible ranks of witnesses by replacement, use choice
to select witnesses from the resulting bounded sets, and check
all universal challenges for every index, including every
candidate preceding a proposed least name. The record exists by
the set-length recursion, and all valid records give the same
orders by uniqueness at each step. Requiring the final comparison
to hold, or to fail, thus gives the two promised formulas.
\end{proof}

\section{Which heights occur?}\label{sec:heights}

Write $W=W_{\Omega_1}$ and
\[
        M(\delta)=\bigcap_{b\in F_{\geq\delta}}\HC^{Y_b},
        \qquad \rho(\delta)=\min_{b\in F_{\geq\delta}}\theta_b
                  \quad(\delta<\Omega_1).
\]
By Theorem~\ref{thm:intersection}, $M(\delta)=W_{\rho(\delta)}$.
The minimum can exceed the threshold. For example, $\rho(0)>0$.
We first raise the minimum by requiring the interpretations to
satisfy one more sentence. We then ask when the minimum equals
the prescribed threshold. For equality on a club we use the additional hypothesis of
Theorem~\ref{thm:club}.

\subsection{A strict increase}
Let $\chi_T$ assert that there exists a real passing $G_T$. This
is a parameter-free sentence, expressible as a pure $\Sigma_2$
sentence by \cite[Section~2.2]{Spectra}: the test is in second-order
arithmetic, and the enumeration program is a fixed integer.
Set
\[
        F_0=\{b:G_T(b)\},\qquad
        F_1=\{b\in F_0:b_0(\chi_T)=1\}.
\]

\begin{proposition}\label{prop:raise}
Both families are nonempty lightface $\Sigma^1_3$ sets. Writing
$\theta_i=\min_{b\in F_i}\theta_b$ for $i=0,1$, we have
$\theta_0<\theta_1$ and
\[
      \bigcap_{b\in F_0}\HC^{Y_b}
        =W_{\theta_0}=V_{\theta_0}^{W_{\theta_1}}
        \in W_{\theta_1}=\bigcap_{b\in F_1}\HC^{Y_b}.
\]
\end{proposition}

\begin{proof}
The zero-table test is arithmetic. Take a passing diagram and then,
by \eqref{eq:supply}, an interpretation containing that diagram.
By absoluteness of decoding, the diagram witnesses $\chi_T$
in this interpretation. Hence $F_1$ is nonempty. If $X\models\chi_T$, choose a passing
$b$ in $X$. It passes in $V$ with the same interpretation.
In $X$ the predecessor order from Section~\ref{sec:diagrams}
is a copy of $\theta_b$ on a subset of $\omega$. Hence
$\theta_0\leq\theta_b<\theta_X$. Apply this
to an interpretation attaining $\theta_1$. Theorem~\ref{thm:intersection}
and \eqref{eq:cut} give the equalities, and $W_{\theta_1}$ satisfies
$\ZF$ by Proposition~\ref{prop:zf}, so it contains the indicated
rank segment.
\end{proof}

Thus interpretations of minimum height in $F_0$ deny $\chi_T$,
whereas those in $F_1$ affirm it. The strict inclusion does not
show that the two intersections disagree about $\chi_T$.

\subsection{A club of diagram heights}
For the rest of the paper let $\kappa$ be a measurable cardinal
of $V$, unrelated to the successor of Section~\ref{sec:successor}.
Fix a normal measure on $\kappa$ by \cite[Theorem~10.20]{Jech}.
Assume $B$ is a transitive set model of $T$ of ordinal height
$\kappa$ containing all reals of $V$.
Under these assumptions \eqref{eq:supply} follows from
\cite[Proposition~3.5]{Spectra}, retaining one real of $B$ at a
time. We still require the decoded universes to have the stated
internal determinacy.

\begin{lemma}\label{lem:club}
There is a closed unbounded $C_0\subseteq\Omega_1$ such that
for each $\delta\in C_0$ some passing diagram $b$ has
$\theta_b=\delta$ and $Y_b\equiv B$ in the language of membership.
\end{lemma}

\begin{proof}
All well-order codes of countable type belong to $B$, and their
types are absolute. Hence $\omega_1^B=\Omega_1$. In $V$ choose
witness functions for all existential formulas of the original
language on $B$, using an external well-order of $B$ and default
value $\varnothing$. Add these functions and constants for all
ordinals $\gamma\leq\Omega_1$ to the language used for the construction.

\smallskip\noindent\emph{Homogeneity before choosing the height.}
Color each finite increasing tuple from $\kappa$ by the set
of formulas of the expanded language that it satisfies.
There are at most $\aleph_1$ formulas at each arity, hence at
most $2^{\aleph_1}<\kappa$ colors by inaccessibility of the
measurable cardinal in $V$ \cite[Lemma~10.4]{Jech}. Apply Rowbottom's theorem \cite[Theorem~6G.4 and Corollary~6G.5]{Mos}
to this coloring of finite subsets, using a common palette of
size $2^{\aleph_1}$. We obtain a measure-one set $I$ above
$\Omega_1$ on which the color depends only on the arity.
By substitution of terms, the coloring determines every pure
formula on term addresses.

To find the possible heights, first treat the low ordinals as
inputs to functions. In the terms keep $\Omega_1$ as a constant
and replace the smaller ordinal constants by variables. There are only countably many
templates $\tau(\vec x,\vec y)$, where the $\vec x$ are low ordinal
variables and $\vec y$ are increasing high variables. For a template with $m$ low variables, define
$h_\tau:\Omega_1^m\to\Omega_1$ as follows. Given $\vec x$, evaluate
$\tau(\vec x,\vec y)$ at any increasing tuple $\vec y$ from $I$.
Let $h_\tau(\vec x)$ be this value if it belongs to $\Omega_1$,
and zero otherwise. The choice of $\vec y$ does not affect
$h_\tau(\vec x)$. For each $\gamma<\Omega_1$ the
original color records whether the term equals $\gamma$,
with the low inputs named by constants. This includes terms with no high variables.

Let $C_0$ consist of the countable ordinals closed under these
functions, the constant $\omega$ and the successor function.
These are limit ordinals above $\omega$. Since $\Omega_1$ is
regular and we have countably many finitary functions, $C_0$
is club by \cite[Lemma~II.6.13]{Kunen}.

\smallskip\noindent\emph{The collapse at a chosen height.}
Fix $\delta\in C_0$. Of the ordinal constants used in the coloring,
we retain for the tables only those for ordinals below $\delta$
and the one for $\Omega_1$. For each $k<\omega$ fix one enumeration
$(t^k_m)_{m<\omega}$ of the terms in $k$ variables, allowing dummy
variables. In every table interpret $u_{s,m}$ by applying
$t^{|s|}_m$ to the subtuple indexed by $s$.
On an increasing tuple from $I$, interpret each $c_i$ as the
entry at index $i$ and record the answers to the pure membership
formulas.
The same-table witness clause follows from the witness functions,
and relabeling preserves answers by homogeneity. The rank and tail
conclusions of \cite[Lemma~3.4]{Spectra} apply: each address depends
only on its indicated subtuple, the interpretations are fixed across
lengths, and these countable tables have fewer than $\kappa$
possible values. Intersect the measure-one set given by that lemma with
$I$. The intersection still has measure one and gives the same
tables as $I$, so our tables satisfy the rank and tail conditions.
Every countable well-order embeds into $I$;
evaluation there rules out a descending membership sequence.
Thus we have a passing real $b$ whose zero table has the pure
theory of $B$.

The zero table identifies the empty-support term for
$\Omega_1$ as the first uncountable ordinal. In any table, a predecessor of this
term evaluates in $B$ to some $\gamma<\Omega_1$. The term representing this predecessor has all its low
arguments below $\delta$. Closure under the corresponding
$h_\tau$ gives $\gamma<\delta$, so the table equates the term
with the retained constant for $\gamma$. Conversely all constants below
$\delta$ occur and have their actual order. These claims cover
all finite supports, so the predecessor order after quotient has
type exactly $\delta$. It is the \emph{collapse} of the term
for $\Omega_1$ that equals $\delta$.
\end{proof}

\subsection{The elementary chain}
\begin{proof}[Proof of Theorem~\ref{thm:club}]
In $V$ choose witness functions for the countably many existential
formulas of $(W,\in)$, with default value $\varnothing$. This
uses no axioms in $W$. For
each $\eta<\Omega_1$, all their values on finite tuples from
$W_\eta$ lie in one $W_{h(\eta)}$ for some $h(\eta)<\Omega_1$:
$W_\eta$ is countable in $V$, $W$ is the union of the levels,
and $\Omega_1$ is regular in $V$.
Add $h$ to the functions defining $C_0$ and apply
\cite[Lemma~II.6.13]{Kunen} again to obtain a club $C\subseteq C_0$.
Fix $\delta\in C$. The entries of any finite tuple from
$W_\delta$ lie in some $W_\eta$ with $\eta<\delta$.
Since $h(\eta)<\delta$, the witness functions send this tuple
back into $W_\delta$. The Tarski--Vaught test \cite[Proposition~2.3.5]{Marker}
gives $W_\delta\prec W$. For two such levels, the smaller is elementary
in the larger: both agree with the union on formulas with
parameters from the smaller level.

For $\delta\in C$, Lemma~\ref{lem:club} gives
$F_{=\delta}\ne\varnothing$ and hence $\rho(\delta)=\delta$.
By Theorem~\ref{thm:intersection}, the intersection over this
fixed-height family and the tail intersection $M(\delta)$ both
equal $W_\delta$. Theorem~\ref{thm:structure} gives
$\ZFC+\GCH+(V=\HOD)$ at each such level. Elementarity transfers
these assertions to $W$. For $\delta<\epsilon$ in $C$, \eqref{eq:cut} gives
$W_\delta=V_\delta^{W_\epsilon}\in W_\epsilon$. For each $\delta\in C$, the diagram $b$ supplied by
Lemma~\ref{lem:club} at height $\delta$ satisfies $Y_b\equiv B$.
\end{proof}

The countable-model argument of Section~\ref{sec:successor} was
not used at $\Omega_1$. Nor is $W$ an intersection of the
hereditarily countable parts of universes containing all reals:
such an intersection contains all reals, whereas every real in
$W$ belongs to the externally countable $W_{\omega+1}$.

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:sentence}
Under the additional hypotheses of Theorem~\ref{thm:club}, every
universe $X$ has $W_{\theta_X}\in\HOD^X$ and satisfies the following
parameter-free assertion, expressible by a $\Sigma_1$ sentence:
there is a transitive set model of $\ZFC+\GCH$ with unboundedly
many rank segments fully elementary in it.
\end{corollary}

\begin{proof}
If $\theta_X<\Omega_1$, apply Theorem~\ref{thm:structure}.
If $\theta_X=\Omega_1$, Lemma~\ref{lem:rec} makes $W$ ordinal
definable in $X$. Since $C$ is unbounded in $\Omega_1$, each
element of $W$ belongs to some $W_\delta$ with $\delta\in C$. Each such
level belongs to $\HOD^X$ by Theorem~\ref{thm:structure}; hence
$W\in\HOD^X$. No copy of $C$ in $X$ is needed.

In both cases the witness is $W_{\theta_X}$. Satisfaction for
this set and its rank segments is absolute, and each ordinal
witnessing reflection belongs to $X$.
\par
For the complexity claim,
existentially supply the transitive set, $\omega$, the syntax and
axiom computation tables, the finite assignments and satisfaction
table for the model, and the corresponding ranks and tables for
each ordinal in the model. Check $\omega$ as the least nonzero limit ordinal;
check syntax and the recursive axiom tests by finite computations
indexed by integers. Finite assignments are checked by requiring
the empty assignment, closure under appending each domain element
and correct finite-sequence format for every entry. The truth clauses
now quantify only over the supplied sets. Check each level by the
fixed internal rank formula in the full satisfaction table.
Unboundedness and agreement on all formulas with assignments in
the smaller domain are likewise bounded checks. Conversely these
tables exist by recursion and replacement in $\ZF$. The witnesses
need not be the same in different universes.
\end{proof}

\clearpage
\section*{AI disclosure}
This work was developed with the assistance of GPT-6.3 Astra.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}